\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            pdfusetitle,bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{computation}[theorem]{Computation}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Qbar}{\overline{\QQ}}
\newcommand{\Ql}{\QQ_\ell}
\newcommand{\Zl}{\ZZ_\ell}
\newcommand{\Qlbar}{\overline{\QQ}_\ell}
\newcommand{\Fl}{\FF_\ell}

\newcommand{\GQ}{G_{\QQ}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\End}{\mathrm{End}}

\newcommand{\Tr}{\mathrm{Tr}}

\newcommand{\disc}{\mathrm{disc}}

\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\cris}{\mathrm{cris}}
\newcommand{\CH}{\mathrm{CH}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\lift}{\mathcal{A}_*}
\newcommand{\extlink}[2]{\href{#1}{#2}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}

\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{computation}{Computation}{Computations}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/hypothesis/begin}{\crefalias{theorem}{hypothesis}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\AddToHook{env/notation/begin}{\crefalias{theorem}{notation}}
\AddToHook{env/computation/begin}{\crefalias{theorem}{computation}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/question/begin}{\crefalias{theorem}{question}}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\Crefname{example}{Example}{Examples}
\crefname{notation}{Notation}{Notations}
\Crefname{notation}{Notation}{Notations}
\crefname{computation}{Computation}{Computations}
\Crefname{computation}{Computation}{Computations}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{question}{Question}{Questions}
\Crefname{question}{Question}{Questions}

\begin{document}
\title[Tate classes on powers of a reciprocal threefold]{Tate classes on all powers of the reductions of a reciprocal threefold}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}

\author{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\email{vedranmendusic@gmail.com}

\dedicatory{Research manuscript}
\date{1 January 2027}
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Tate classes on all powers of the reductions of a reciprocal threefold}}
\subjclass[2020]{Primary 14C25, 14G15; Secondary 11G40, 11F80, 14J32}
\keywords{Tate conjecture, double octics, monodromy, Frobenius fields, integral cycles, specialisation}
\begin{abstract}
For a fixed threefold with twelve-dimensional odd cohomology
we prove the rational Tate conjecture on all powers, over every
finite extension of the residue field, at a set of primes of relative
density one in each fixed Chebotarev class. For each such prime
we give an explicit integer $b_p$ such that $2b_p^{\lfloor n/2\rfloor}$
kills the integral cokernel on the $n$-th power in every codimension
at each coefficient prime different from the characteristic.
Our argument uses independence of the reciprocal eigenvalue pairs,
a calculation of integral boundary classes and interpolation by
Frobenius graphs. We also prove a lifting criterion at 13. A Tate
class in characteristic zero is algebraic if its specialisation is a
linear combination of at most three rational cycle classes.
The lifting argument applies simultaneously to all powers and codimensions.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and main results}\label{sec:main}

On a smooth projective variety over a finite field, reciprocal
Frobenius eigenvalues can force every invariant tensor on every power
to be built out of pairs. Two issues remain even when such a
description is available. One must control the algebraicity of the
pairing tensors and the denominators introduced by the spectral
projectors. We address both issues for the separate-root cover
underlying a reciprocal double octic. We also ask how much of an
obstruction to algebraicity in characteristic zero can be read from
the intersection numbers at a single reduction.

Our geometric inputs are the construction and projector description
of \cite{SevenVIII,SevenIX,SevenX}. The method of using regularity
of Frobenius on powers is related to the work of Zarhin
\cite{R7ZK,R7ZC} and Milne \cite[Theorem~5.1]{R7Milne}.
We retain the integral content of interpolation on the full middle
lattice. For lifting, the obstruction is detected by the ten
two-subsets of the five Frobenius pairs, which give lower bounds on
dimensions of spaces of intersection numbers.
\subsection{Setting and standing facts}\label{ss:setting}
We recall the geometry and specify the normalisations of Frobenius and the projectors. Let
\begin{equation}\label{eq:lift}
 \lift=\bigl((a_i,b_i)\bigr)_{1\le i\le4}=\bigl((1,2),\ (1,-9),\ (1,\tfrac79),\ (\tfrac17,-\tfrac12)\bigr),
 \qquad A_i=a_ib_i,\qquad \prod_{i=1}^4A_i=1 ,
\end{equation}
and $f_i(z)=(1-a_iz)(1-b_iz)$. Let $X$ be the smooth projective toric threefold of~\cite[Section~4]{SevenVIII}, a
small resolution of the closure in $(\mathbb P^1)^4$ of the torus $z_1z_2z_3z_4=1$, and let $Y\to X$ be the
smooth projective cover with group $\Delta_{\rm cov}=\{\pm1\}^4$ constructed there, given over the torus by the four
equations $y_i^2=f_i(z_i)$; it is defined over $\QQ$. Let $\chi\colon\Delta_{\rm cov}\to\{\pm1\}$ be the product of the
four coordinates and $e_\chi=\frac1{16}\sum_{\sigma\in\Delta_{\rm cov}}\chi(\sigma)\sigma^*$. The quotient of $Y$ by the
kernel of $\chi$ is the double cover $w^2=f_1(z_1)f_2(z_2)f_3(z_3)f_4(z_4)$ of $X$. In the coordinates
$z_i=x_{i+1}/x_i$ on $\mathbb P^3$, the indices being read modulo four, one has
$\prod_if_i(z_i)=(x_1x_2x_3x_4)^{-2}\prod_i(x_i-a_ix_{i+1})(x_i-b_ix_{i+1})$, so this double cover is birational
to the double octic
\[
 w^2=\prod_{i=1}^4(x_i-a_ix_{i+1})(x_i-b_ix_{i+1}),
\]
which is called \emph{reciprocal} because $\prod_iA_i=1$~\cite{SevenX}.
Our statements on powers of $Y$ concern the smooth cover obtained
by adjoining the four square roots separately. A statement about
all classes on a resolution of its double-cover quotient would
also require an analysis of the exceptional divisors of that resolution.
We use the following geometric facts.
\begin{enumerate}[label=\textup{(F\arabic*)},ref=\textup{(F\arabic*)},leftmargin=11mm]
\item\label{F1} \emph{The involution and the two factors}~\cite[Section~3 and Theorems~3.1, 5.1, 6.1]{SevenX}.
 Since $f_i(1/(A_iz))=f_i(z)/(A_iz^2)$, the map $z_i\mapsto1/(A_iz_i)$ preserves the torus and the branch
 locus. It extends to $X$ and lifts to an automorphism $J$ of $Y$ with $J^2=\id$, defined over
 $K=\QQ(\gamma_1,\gamma_2,\gamma_3)$ by $y_i\mapsto y_i/(\gamma_iz_i)$, where $\gamma_i^2=A_i$ and
 $\gamma_1\gamma_2\gamma_3\gamma_4=1$; it commutes with $\Delta_{\rm cov}$, and its conjugate by an element of
 $\Gal(K/\QQ)$ is $J\circ\sigma$ with $\sigma\in\Delta_{\rm cov}$, $\chi(\sigma)=1$. The operators
 $e_\pm=\frac12e_\chi(1\pm J^*)$ are therefore orthogonal idempotent correspondences of $Y$ defined over $\QQ$,
 with coefficients in $\ZZ[\frac12]$, and for every prime $\ell$
 \[
  W_\ell:=e_-H^3_{\et}(Y_{\Qbar},\Ql),\qquad U_\ell:=e_+H^3_{\et}(Y_{\Qbar},\Ql)\cong H^1_{\et}(E_{\Qbar},\Ql)(-1)
 \]
 have dimensions $10$ and $2$, where $E\colon y^2=\tfrac{10}{7}\,x(x-1)(x-\tfrac{35}{3})$.
\item\label{F2} \emph{Concentration and Hodge numbers}~\cite[Proposition~4.2]{SevenVIII},
 \cite[Theorem~3.1]{SevenX}. The projector $e_\chi$ is zero on $H^k(Y)$ for $k\ne3$. The Hodge structure
 $e_-H^3(Y(\CC),\QQ)$ has Hodge numbers $h^{3,0}=h^{0,3}=1$, $h^{2,1}=h^{1,2}=4$.
\item\label{F3} \emph{Pairing.} The cup product restricts to a perfect alternating pairing
 $W_\ell\times W_\ell\to\Ql(-3)$, equivariant for $\GQ=\Gal(\Qbar/\QQ)$, and $W_\ell$, $U_\ell$ are orthogonal;
 this follows from \ref{F1}, because automorphisms preserve the cup product.
\item\label{F4} \emph{Good reduction and traces}~\cite[Theorem~A and Proposition~7.1]{SevenIX},
 \cite[Section~4, Theorem~5.1 and Proposition~7.1]{SevenX}. For a prime $p\notin S_0=\{2,3,5,7\}$ the reductions of the rows
 satisfy $a_ib_i\not\equiv0$, $a_i\not\equiv b_i$ and $s_1s_2s_3s_4\not\equiv1$ for all choices
 $s_i\in\{a_i,b_i\}$; under these conditions the construction of $Y$, with the action of $\Delta_{\rm cov}$, gives a
 smooth projective scheme over $\ZZ_{(p)}$. Here $J$ itself is taken
 after adjoining the $\gamma_i$, a finite \'etale extension at these
 primes since $2$ and the $A_i$ are units. On the two charts of a row
 inversion exchanges $y_i$ and $y_i/z_i$ up to units. On the base
 it interchanges zero and infinity and preserves the resolving fan.
 The sign computation in \ref{F1} descends $e_\chi J^*$ and hence
 both rational projectors to the original base. For $p\notin S_0$, $r\ge1$, $q=p^r$ and $\ell\ne p$, put
 $a_q(E)=q+1-\# E(\FF_q)$. Then
 \begin{equation}\label{eq:traces}
  \Tr(F_p^r\mid W_\ell)=\tfrac12(D_q-C_q),\qquad \Tr(F_p^r\mid U_\ell)=-\tfrac12(C_q+D_q)=q\,a_q(E),
 \end{equation}
 where $F_p$ is a geometric Frobenius element, $C_q$ is the sum in~\cite[Proposition~7.1]{SevenIX} and
 $D_q$ its twisted analogue~\cite[Section~4]{SevenX}; both are recalled in \cref{ss:data}. The twisted trace identity is proved in \cref{lem:twisted}.
\end{enumerate}
The following consequences of these geometric facts are proved in \cref{ss:general}.
\begin{enumerate}[label=\textup{(P\arabic*)},ref=\textup{(P\arabic*)},leftmargin=11mm]
\item\label{P1} For $p\notin S_0$ and $\ell\ne p$, $W_\ell$ is unramified at $p$ and
 $P_p(X)=\det(X-F_p\mid W_\ell)\in\ZZ[X]$ does not depend on $\ell$; its roots have complex absolute value
 $p^{3/2}$. The same polynomial is the characteristic polynomial of the crystalline Frobenius on
 $D_{\cris}(W_p)$.
\item\label{P2} $\GQ$ acts on $W_\ell$ through $\GSp(W_\ell)$ with multiplier $\chi_\ell^{-3}$, where
 $\chi_\ell$ is the cyclotomic character; $F_p$ has multiplier $p^3$, and
 \begin{equation}\label{eq:Rp}
  P_p(X)=X^5\,R_p\bigl(X+p^3/X\bigr),\qquad R_p\in\ZZ[Y]\ \text{monic of degree }5 .
 \end{equation}
\item\label{P3} $W_\ell$ is de~Rham at $\ell$ with Hodge--Tate weights (giving $\Ql(1)$ weight $-1$) $0,1,1,1,1,2,2,2,2,3$; in particular
 $\dim_{\Ql}\operatorname{gr}^0D_{\dR}(W_\ell)=1$. For $\ell\notin S_0$ it is crystalline.
\end{enumerate}
The \emph{algebraic monodromy group} $G_\ell\subset\GSp(W_\ell)$ is the Zariski closure of the image of $\GQ$.
The Frobenius polynomials $P_p$ were computed for the ten primes $11\le p\le43$ (\cref{tab:frob}).

Write $\rho_\ell$ for the action on $W_\ell$ and $\mu$ for the multiplier
of a symplectic similitude. For a good prime $p\ne\ell$ abbreviate
$w_r(p)=\Tr(F_p^r\mid W_\ell)$ to $w_r$ when $p$ is fixed. The middle cohomology
and its rational summands are denoted by $H$, $W$, $U$ if a realisation is clear.
The primitive lattices $M_W,M_U$ are obtained by intersection with the
integral middle cohomology modulo torsion. If $V$ has an alternating
pairing, $P_V$ denotes its inverse pairing tensor, with the sign convention
fixed by duality. For a basis $(v_i)$ and the dual basis $(v^i)$
with $\langle v_i,v^j\rangle=\delta_{ij}$ we use
$\sum_i v_i\otimes v^i$ for the tensor, suppressing its Tate twist.
Reversing its two factors reverses its sign and does not change the
lattice generated by its placements.

\subsection{Main results}
By a Tate class over a field $k$ we mean a class in even degree
$2c$ and twist $c$ fixed by its absolute Galois group. The rational
Tate assertion means surjectivity of the cycle class map from
$\operatorname{CH}^c\otimes\Ql$ onto this space. In the integral
version use $\Zl$ on both sides. A rational algebraic cycle class
here means the class of a cycle with coefficients in $\QQ$, a
stronger requirement than being a $\Ql$-linear combination of such
classes. An \emph{exceptional coefficient prime} is an $\ell$ with
$G_\ell\ne\GSp(W_\ell)$, distinct in role from a prime of reduction $p$.
Write $Y_p$ for the good reduction at $p\notin S_0$.
In every specialisation choose a place above $p$ and use smooth
proper base change at $\ell\ne p$. The choices are fixed throughout
any one test. A full signed
group means that the action on the roots of $P_p$ gives all
permutations preserving their partition into pairs of product $p^3$.
Write $\disc$ and $\operatorname{Res}$ for the discriminant and
resultant. For $S_p(X)=R_p(X)(X-pa_p(E))$ set
\[
 b_p=|\disc(S_p)\operatorname{Res}(S_p,X^2-4p^3)|.
\]
\begin{maintheorem}[All powers in finite characteristic]\label{thm:R7T}
For a density-one set of good primes $p$, including $13,17,23,37,43$,
the rational Tate conjecture holds for all powers of $Y_p$ over
every finite extension $k/\FF_p$ and for every $\ell\ne p$.
There is an explicit nonzero integer $b_p$, independent of the
power and of $\ell$, such that in every codimension the integral
cycle map on $Y_p^n$ has cokernel killed by
\[
             [k\FF_{p^2}:k]\, b_p^{\lfloor n/2\rfloor}.
\]
\end{maintheorem}
See \cref{thm:R7finite,cor:R7den}. The input on independence comes
from the action of even signed permutations. It also separates
the rank-ten factor from arbitrary products of small-dimensional
auxiliaries as in \cref{cor:R7external}. The exact dimensions
$104$ and $56$ and a four-vector equivalent of full monodromy are
given in \cref{prop:R7exact,thm:R7four}. These dimensions refer
to the linear span of Galois matrices on middle cohomology in the
full and exceptional cases, respectively. By \cref{thm:R7quad}, an exceptional prime would even force
independence of all ten quadratic moment monomials over the
maximal solvable extension of $\QQ$. By \cref{cor:R7charzero}
it would give a one-dimensional defect of rational Tate in
codimension three on the square over $\QQ$. The criterion still
requires relative position information at a putative exceptional
prime.
\subsection{Specialisation and lifting}
There is a test on a single reduction for classes in arbitrary
codimension. The prime of reduction in the first assertion can be
kept fixed even as the power grows.

\begin{maintheorem}[A lifting criterion]\label{thm:frontlift8}
Let $\ell\ne13$. If an $\ell$-adic Tate class on any power of $Y$
over a number field specialises at $13$ to a $\Ql$-linear
combination of at most three rational algebraic cycle classes
over $\overline{\FF}_{13}$, it is algebraic over $\Qbar$ with
$\Ql$-coefficients. Moreover at every $p\notin S_0$ with full
signed group the rational Tate assertion of \cref{thm:R7T} holds
even if the elliptic factor is supersingular.
\end{maintheorem}
The test uses the dimensions of spaces of intersection numbers
and of their products in \cref{thm:R8spec,cor:R8lifting}. It puts
no a priori bound on how many cycles are needed at $13$. The last
assertion is \cref{thm:R8ss} and uses \cite{R8Ruled}. It does not
extend the integral annihilator to the six new reductions.

The density assertion holds within each prescribed Chebotarev class,
as shown in \cref{thm:R7finite}. The conclusions on numerical
equivalence and the Lefschetz standard conjecture appear in
\cref{cor:R7standard}.

\section{Proof strategy and dependencies}\label{strategy}
\begin{center}
\begin{tikzpicture}[node distance=8mm, every node/.style={font=\footnotesize,align=center},
 pnode/.style={draw,rounded corners=2pt,text width=40mm,minimum height=13mm,inner sep=2pt},
 ext/.style={pnode,draw=citeblue,dashed},
 main/.style={pnode,thick,fill=black!6},
 flow/.style={-{Stealth[length=1.8mm]},thin}]
\node[ext] (n0) at (0.0,0) {Geometric inputs\\\cite{SevenVIII,SevenIX,SevenX}};
\node[ext] (n1) at (5.15,0) {Modularity\\\cite{Pan}};
\node[ext] (n2) at (10.3,0) {Maximality\\\cite{Larsen}};
\node[pnode] (n3) at (0.0,-2) {Middle diagonal\\\cref{cor:descent-eight}};
\node[pnode] (n4) at (5.15,-2) {Block alternatives\\\cref{thm:A,thm:B}};
\node[pnode] (n5) at (10.3,-2) {Signed Weyl group\\\cref{thm:weyl}};
\node[pnode] (n6) at (0.0,-4) {Moment ranks\\\cref{thm:R7quad,thm:R8spec}};
\node[pnode] (n7) at (5.15,-4) {Interpolation\\\cref{thm:R7finite,cor:R7den}};
\node[pnode] (n8) at (10.3,-4) {Independence\\\cref{thm:R7radical}};
\node[main] (n9) at (0.0,-6) {Lifting in all degrees\\\cref{thm:frontlift8}};
\node[main] (n10) at (5.15,-6) {Powers over finite fields\\\cref{thm:R7T}};
\node[ext] (n11) at (10.3,-6) {Elliptic correspondence\\\cite{R8Ruled,R8Tate66}};
\draw[flow] (n0) -- (n3);
\draw[flow] (n0) -- (n4);
\draw[flow] (n1) -- (n4);
\draw[flow] (n2) -- (n5);
\draw[flow] (n4) -- (n5);
\draw[flow] (n3) -- (n6);
\draw[flow] (n4) -- (n7);
\draw[flow] (n4) -- (n6);
\draw[flow] (n5) -- (n8);
\draw[flow] (n8) -- (n7);
\draw[flow] (n6) -- (n9);
\draw[flow] (n7) -- (n10);
\draw[flow] (n11.south) -- ++(0,-0.31) -| (n9.south);
\end{tikzpicture}

\small Dashed boxes indicate external inputs. Arrows point from an input
to its use. Shaded boxes identify the principal conclusions.
\end{center}

The ordinary case of \cref{thm:R7T} uses only the interpolation
argument. For the supersingular extension in \cref{thm:frontlift8},
\cref{lem:R8ruled,thm:R8ss} connect the last external input to the
two-dimensional factor. The single-prime lifting bound itself uses
the moment ranks. The calculation through $997$ supplies examples
and simultaneous tests, independently of the proof of density one.
\section{Frobenius polynomials and Frobenius tori}\label{sec:data}

The properties \ref{P1}, \ref{P2}, \ref{P3} are derived from the standing facts; the ten Frobenius
polynomials are listed with the checks they were subjected to; and their Galois groups are determined, which
gives Frobenius tori of maximal rank.

\subsection{General facts}\label{ss:general}
The three properties follow from standard theorems.

\emph{Proof of \ref{P1}.} Let $p\notin S_0$ and let $Y_p$ be the reduction modulo $p$ of the smooth projective
model of \ref{F4}. For $\ell\ne p$, smooth and proper base change shows that $H^k_{\et}(Y_{\Qbar},\Ql)$ is
unramified at $p$ and isomorphic, compatibly with $\Delta_{\rm cov}$, with $J$ and with Frobenius, to
$H^k_{\et}(Y_{p,\overline{\FF}_p},\Ql)$. The correspondence $e_-=e_-e_\chi$ is zero on $H^k$ for $k\ne3$ by
\ref{F2}, so by the Lefschetz trace formula for correspondences
\[
 \Tr(F_p^r\mid W_\ell)=-\sum_k(-1)^k\Tr\bigl(F_p^r\circ e_-\mid H^k_{\et}(Y_{p,\overline{\FF}_p},\Ql)\bigr)
\]
is, up to the factor $-\frac1{32}$, the intersection number on $Y_p\times Y_p$ of the graph of the $r$-th power
of the Frobenius endomorphism with the transpose of the integral graph combination $E_-=32e_-$: a rational number
independent of $\ell$. Hence $P_p\in\QQ[X]$ does not depend on $\ell$. Its roots are eigenvalues of $F_p$ on
$H^3$ of a smooth projective variety over $\FF_p$, so they are algebraic integers of absolute value $p^{3/2}$
by Deligne~\cite{DeligneWeilII}, and $P_p\in\ZZ[X]$.

For the crystalline statement, recall that the crystalline cohomology of $Y_p$ is a Weil cohomology with a
Lefschetz trace formula, and that the K\"unneth projectors $\pi_k$ of $Y_p$ are algebraic, by Katz and
Messing~\cite[Theorem~2]{KatzMessing}. The trace of the idempotent induced by $e_-\circ\pi_k$ on $H^k_{\cris}$ is
$(-1)^k$ times an intersection number, hence equal to the trace of $e_-$ on $H^k_{\et}$, which is zero for
$k\ne3$; an idempotent of trace zero is zero. So $e_-$ vanishes on $H^k_{\cris}$ for $k\ne3$, and the Lefschetz
formula expresses the traces of the powers of the Frobenius endomorphism on $e_-H^3_{\cris}$ by the same
intersection numbers as above. By the crystalline comparison theorem~\cite{Tsuji}, which is compatible with
correspondences, $D_{\cris}(W_p)=e_-H^3_{\cris}(Y_p)\otimes\QQ$, with its Frobenius. Hence $P_p$ is the
characteristic polynomial of the crystalline Frobenius on $D_{\cris}(W_p)$.

\emph{Proof of \ref{P2}.} The cup product is $\GQ$-equivariant with values in $\Ql(-3)$, on which $\GQ$ acts by
$\chi_\ell^{-3}$ and $F_p$ by $p^3$. For $A\in\GSp_{10}$ with multiplier $m$, the top exterior
power of the alternating form, taken as the fifth wedge power, gives
$\det A=m^5$. The defining matrix identity conjugates $A$ to
$m\,{}^t A^{-1}$. Hence the eigenvalues of $A$ are permuted
by $\alpha\mapsto m/\alpha$, so $\det(X-A)=\sum_{i=0}^{10}c_iX^{10-i}$ satisfies $c_{10-i}=m^{5-i}c_i$ and
\[
 X^{-5}\det(X-A)=c_5+\sum_{i=0}^4c_i\Bigl(X^{5-i}+\bigl(\tfrac mX\bigr)^{5-i}\Bigr).
\]
Since $X^k+(m/X)^k$ is a monic polynomial of degree $k$ in $Y=X+m/X$ with coefficients in $\ZZ[m]$, this
is $R(Y)$ for a monic quintic $R$ with coefficients in $\ZZ[m,c_1,\dots,c_5]$. With $A=\rho_\ell(F_p)$ and
$m=p^3$ this is~\eqref{eq:Rp}.

\emph{Proof of \ref{P3}.} By the de~Rham comparison theorem~\cite{Tsuji}, which is compatible with
correspondences, $W_\ell$ is de~Rham at $\ell$ and $D_{\dR}(W_\ell)=e_-H^3_{\dR}(Y/\QQ)\otimes\Ql$ with its Hodge
filtration, whose graded pieces have the dimensions $1,4,4,1$ given by \ref{F2}. For $\ell\notin S_0$ the
variety $Y$ has good reduction at $\ell$ by \ref{F4}, and $W_\ell$ is crystalline. \qed

\subsection{The ten polynomials}\label{ss:data}
For $q=p^r$ let $\eta_q$ be the quadratic character of $\FF_q^\times$ extended by zero, $f_i(z)=(1-a_iz)(1-b_iz)$,
$\varepsilon_i=\eta_q(A_i)$, $e_k$ the elementary symmetric functions of $\varepsilon_1,\dots,\varepsilon_4$, and
\[
 T_q=\sum_{\substack{z\in(\FF_q^\times)^4\\ z_1z_2z_3z_4=1}}\prod_{i=1}^4\eta_q\bigl(f_i(z_i)\bigr),\qquad
 C_q=T_q+e_1+(q+1)e_2+e_3 .
\]
The sum $D_q$ is the analogue of $T_q$ on the norm-one torus: the $z_i$ run through the elements of
$\FF_{q^2}^\times$ with $z_i^{q+1}=1/A_i$ and $z_1z_2z_3z_4=1$, and the character is $\eta_q$ of the values
$A_i\Tr_{\FF_{q^2}/\FF_q}(z_i)-a_i-b_i\in\FF_q$~\cite[Section~4]{SevenX}. Both sums are fourfold convolutions on
cyclic groups, of orders $q-1$ and $q+1$, and were evaluated for $r\le5$ and $11\le p\le43$
for the table below. The programs in \cref{sec:code} need only the split
sum. Indeed it suffices to compute
$T_q$ and $a_q(E)$ and use $w_r=-C_q-q a_q(E)$. The traces~\eqref{eq:traces} for $r\le5$ determine $P_p$ by Newton's
identities and the functional equation.

\begin{lemma}[Twisted trace by fixed points]\label{lem:twisted}
At every odd good reduction and for all extensions of size $q$,
$\Tr(F_q J^*\mid e_\chi H^3)=-D_q$. In $d$ reciprocal rows the alternating
trace on the product-character part is the analogous twisted sum. When that
part is concentrated in the middle its trace has sign $(-1)^{d-1}$.
\end{lemma}
\begin{proof}
On geometric points first apply the $q$-power endomorphism, then $J$,
then $\sigma\in\Delta_{\rm cov}$. The trace formula applies over the algebraic closure
even when $J$ is not rational over the base field. All fixed points are simple
because the differential of Frobenius is zero. There are none on the boundary,
since a zero in any row is sent to a pole and conversely. On the torus the
fixed base coordinates satisfy $z_i^{q+1}=1/A_i$ and $\prod z_i=1$.
In particular they are in $\FF_{q^2}$.
If some $y_i=0$, the two choices of $\sigma_i$ cancel in the signed sum.
Otherwise each of the $2^d$ lifts has exactly one choice of signs, since
\[
 \sigma_i=\gamma_i z_i y_i^{q-1},\qquad
 (\gamma_i z_i y_i^{q-1})^2=A_i z_i^2 f_i(z_i^q)/f_i(z_i)=1 .
\]
The product is $(\prod y_i)^{q-1}$, independent of the lift. Now
$f_i(z_i)/z_i=A_i(z_i+z_i^q)-a_i-b_i$ is rational over $\FF_q$ and
$\prod_i f_i(z_i)=\prod_i(f_i(z_i)/z_i)$. Hence the product of signs equals
the quadratic character in $D_q$. Dividing the weighted count by $2^d$ gives
the alternating trace, by cyclic invariance of trace and the definition of
$e_\chi$. Apply \ref{F2} in four rows. Together with the untwisted identity
of \cite[Proposition~7.1]{SevenIX} this proves the two projector formulas
in \eqref{eq:traces} independently of the identification with $E$.
The cited proposition is stated for $\ell\ne 2,p$. To include $\ell=2$,
apply the trace formula to the rational sum of graphs
$e_\chi=2^{-4}\sum_{\sigma\in\Delta_{\rm cov}}\chi(\sigma)\sigma^*$ composed
with Frobenius. Its alternating trace is independent of $\ell\ne p$,
as it is the same weighted sum of intersection numbers. By \ref{F2} and
smooth proper base change only degree three occurs. The denominator
$16$ is invertible in $\QQ_2$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrl@{}}
\toprule
$p$ & $w_1(p)$ & $a_p(E)$ & coefficients of $Y^4,Y^3,Y^2,Y,1$ in $R_p$\\
\midrule
$11$ & $-148$ & $4$ & $(148,\ 5\,280,\ -170\,368,\ -13\,970\,176,\ -224\,885\,760)$\\
$13$ & $-14$ & $2$ & $(14,\ -12\,792,\ -100\,048,\ 37\,436\,880,\ -114\,244\,000)$\\
$17$ & $-2$ & $6$ & $(2,\ -23\,256,\ 4\,624,\ 114\,846\,288,\ -1\,077\,086\,816)$\\
$19$ & $96$ & $0$ & $(-96,\ -20\,064,\ 1\,755\,904,\ 26\,338\,560,\ -2\,668\,974\,080)$\\
$23$ & $-168$ & $8$ & $(168,\ -41\,952,\ -7\,583\,744,\ -65\,409\,792,\ 10\,889\,172\,992)$\\
$29$ & $-150$ & $10$ & $(150,\ -66\,584,\ -9\,109\,712,\ 655\,966\,544,\ 61\,176\,977\,376)$\\
$31$ & $232$ & $-8$ & $(-232,\ -117\,056,\ 24\,109\,568,\ 1\,464\,287\,232,\ -121\,047\,744\,512)$\\
$37$ & $146$ & $2$ & $(-146,\ -222\,296,\ 30\,818\,928,\ 6\,231\,534\,672,\ 199\,290\,784\,096)$\\
$41$ & $6$ & $-2$ & $(-6,\ -279\,128,\ 779\,984,\ 14\,270\,506\,576,\ -281\,310\,159\,072)$\\
$43$ & $264$ & $-8$ & $(-264,\ -360\,512,\ 79\,048\,448,\ 31\,263\,424\,512,\ -5\,881\,431\,736\,320)$\\
\bottomrule
\end{tabular}
\caption{The Frobenius quintics $R_p$ of the fibre $\lift$, with $P_p(X)=X^5R_p(X+p^3/X)$,
$w_1(p)=\Tr(F_p\mid W_\ell)$, and the trace $a_p(E)$ of the elliptic factor.}\label{tab:frob}
\end{table}

\begin{computation}\label{comp:frob}
For the ten primes $11\le p\le43$ and $r\le5$: (a) the two direct sums were compared to an integer
convolution calculation through $p=31$. The direct floating-point calculations are
consistency checks. For the larger primes the integer route uses only $T_q$ and
the elliptic recurrence, avoiding any rounding assumption on $D_q$. (b) the second identity
of~\eqref{eq:traces} holds, with $a_q(E)$ obtained by counting points on $E$; (c) Newton's identities give
integers; (d) all ten roots of $P_p$ have absolute value $p^{3/2}$, verified exactly: the squarefree part of
$R_p$ has all its roots real and in the interval $|Y|\le2p^{3/2}$, by Sturm sequences; (e) the Newton polygon of
$P_p$ at $p$ is the Hodge polygon, with slopes $0,1^4,2^4,3$. Consequently the roots $\alpha+p^3/\alpha$ of
$R_p$ have $p$-adic valuations $0,1,1,1,1$; in particular $p\nmid w_1(p)$, and the coefficient of $Y^{5-i}$ in
$R_p$ is divisible by $p^{i-1}$ for $1\le i\le5$.
\end{computation}

\subsection{Galois groups}\label{ss:galois}
The Galois groups of the polynomials $P_p$ are certified by reductions modulo auxiliary primes.

\begin{lemma}\label{lem:WC5}
Let $m$ be a nonzero integer, $R\in\ZZ[Y]$ a monic quintic and $P(X)=X^5R(X+m/X)$. Assume that there are primes
$a,b,c_1,c_2$ such that
\begin{enumerate}
\item[\textup{(a)}] $R$ is irreducible modulo $a$;
\item[\textup{(b)}] $R$ modulo $b$ is the product of an irreducible quadratic and an irreducible cubic;
\item[\textup{(c)}] $P$ is irreducible modulo $c_1$;
\item[\textup{(d)}] $P$ modulo $c_2$ is squarefree with irreducible factors of degrees $3,3,4$ or $4,6$.
\end{enumerate}
Then the Galois group of $R$ over $\QQ$ is $S_5$, and the Galois group of $P$ is the group
$\mathcal W=(\ZZ/2)^5\rtimes S_5$, of order $3840$, of all permutations of the ten roots of $P$ that commute with
$\alpha\mapsto m/\alpha$.
\end{lemma}
\begin{proof}
By (c), $P$ is irreducible, hence separable. Its roots are $\alpha_i$ and $\alpha_i'=m/\alpha_i$, $1\le i\le5$,
where $x_i=\alpha_i+\alpha_i'$ are the roots of $R$. The Galois group $G$ of $P$ permutes the five pairs
$\{\alpha_i,\alpha_i'\}$, so $G\subset\mathcal W$; let $\pi\colon G\to S_5$ be the action on the pairs, which is
the action on the $x_i$, and $N=\ker\pi\subset(\ZZ/2)^5$, an element of $N$ being recorded by the set of pairs
whose two roots it exchanges.

By (a) and (b), $\pi(G)$ contains a $5$-cycle and an element of cycle type $(2,3)$, whose cube is a
transposition. A subgroup of $S_5$ containing a $5$-cycle and a transposition is $S_5$. Hence $\pi(G)=S_5$.

The subgroup $N$ is normalised by $G$, which acts on $(\ZZ/2)^5=\FF_2^5$ through $\pi(G)=S_5$ by permutation of
the coordinates; so $N$ is an $S_5$-stable subspace of $\FF_2^5$. Such a subspace is $0$, the line spanned by
$\mathbf 1=(1,1,1,1,1)$, the hyperplane $\{\sum v_i=0\}$, or $\FF_2^5$: if it contains a non-constant vector
$v$, say $v_i\ne v_j$, it contains $v+(ij)v=e_i+e_j$, hence all $e_k+e_l$, which span the hyperplane.

By (c) a Frobenius element $\varphi_1$ at $c_1$ acts on the roots as a $10$-cycle. Then $\pi(\varphi_1)$ is a
$5$-cycle, $\varphi_1^5\in N$, and $\varphi_1^5$ has no fixed point; so $\varphi_1^5$ exchanges the two roots of
every pair: $\mathbf 1\in N$. By (d) a Frobenius element $\varphi_2$ at $c_2$ has cycle type $(3,3,4)$ or $(4,6)$
on the roots. An orbit of length $k$ on the roots lies over an orbit of length $k$ or $k/2$ on the five pairs.
In the first case the two orbits of length $3$ lie over the same orbit of length $3$ on the pairs, and the orbit
of length $4$ over an orbit of length $2$, since the lengths on the pairs add up to $5$; in the second case the
orbit of length $6$ lies over one of length $3$ and the orbit of length $4$ over one of length $2$. In both
cases $\varphi_2^6$ is trivial on the pairs, fixes the six roots of the first kind, and acts on the four roots
of the orbit of length $4$ as $\varphi_2^2$, which exchanges the two roots of each of the two pairs. So $N$
contains a vector of weight $2$. A stable subspace containing $\mathbf 1$, of odd weight, and a vector of weight
two is $\FF_2^5$. Hence $N=(\ZZ/2)^5$ and $G=\mathcal W$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rcccclll@{}}
\toprule
$p$ & group & $a,\ b$ & $c_1,\ c_2$ & root$/p$ & $H_p\bmod p$ & over $\QQ_2$ & over $\QQ_3$\\
\midrule
$11$ & split & -- & -- & $4,-4,-4,-4$ & $(1,1,1,1)$ & $(1,1,1,1,1)$ & $(1,1,1,1,1)$\\
$13$ & $S_5$ & $3,\ 7$ & $3,\ 19$ & -- & $(4)$ & $(1,4)$ & $(5)$\\
$17$ & $S_5$ & $7,\ 5$ & $109,\ 107$ & -- & $(1,1,1,1)$ & $(2,3)$ & $(1,4)$\\
$19$ & $S_4$ & $3,\ 7$ & -- & $4$ & $(1,3)$ & $(1,1,1,2)$ & $(1,4)$\\
$23$ & $S_5$ & $5,\ 3$ & $31,\ 3$ & -- & $(4)$ & $(1,1,1,2)$ & $(2,3)$\\
$29$ & $S_4$ & $23,\ 3$ & -- & $-6$ & $(1,1,2)$ & $(1,1,3)$ & $(1,1,3)$\\
$31$ & $S_4$ & $3,\ 7$ & -- & $8$ & $(1,1,2)$ & $(1,2,2)$ & $(1,4)$\\
$37$ & $S_5$ & $7,\ 13$ & $7,\ 13$ & -- & $(1,3)$ & $(2,3)$ & $(1,4)$\\
$41$ & $S_4$ & $3,\ 7$ & -- & $6$ & $(1,1,1,1)$ & $(1,1,1,2)$ & $(1,4)$\\
$43$ & $S_5$ & $17,\ 29$ & $31,\ 47$ & -- & $(4)$ & $(2,3)$ & $(1,2,2)$\\
\bottomrule
\end{tabular}
\caption{For $p=11$: $R_{11}=(Y-44)(Y+44)^3(Y+60)$, and the column ``root$/p$'' lists the roots divisible by
$11$. For $p=13,17,23,37,43$: the Galois group of $R_p$ and the witnesses of \cref{lem:WC5}. For
$p=19,29,31,41$: $R_p=(Y-pc)\,g_p$ with $g_p$ a quartic of Galois group $S_4$, the witnesses being primes modulo
which $g_p$ is irreducible, resp.\ has factor degrees $(1,3)$, and the column ``root$/p$'' gives $c$. The last
three columns give the degrees of the irreducible factors of the slope-one quartic
$H_p(X)=p^{-4}R_p(pX)\bmod p$ over $\FF_p$ and of $R_p$ over $\QQ_2$ and $\QQ_3$.}\label{tab:gal}
\end{table}

\begin{computation}\label{comp:galois}
\textup{(1)} For $p\in\{13,17,23,37,43\}$ the hypotheses of \cref{lem:WC5} hold with the primes of
\cref{tab:gal}; hence $R_p$ has Galois group $S_5$ and $P_p$ has Galois group $\mathcal W$.
\textup{(2)} For $p\in\{19,29,31,41\}$, $R_p=(Y-pc)g_p$ with $c=4,-6,8,6$, and $g_p$ has Galois group $S_4$: it
is irreducible modulo one prime and has factor degrees $(1,3)$ modulo another, and a subgroup of $S_4$
containing a $4$-cycle and a $3$-cycle is $S_4$.
\textup{(3)} The squarefree parts of the discriminants of the nine polynomials $R_p$ ($p=13,17,23,37,43$) and
$g_p$ ($p=19,29,31,41$) are multiplicatively independent modulo squares. Consequently the nine splitting
fields are linearly disjoint over $\QQ$: every nontrivial quotient of $S_5$ or $S_4$ has a quotient of order
two, so a nontrivial intersection of one splitting field with the compositum of the others would contain its
quadratic subfield $\QQ(\sqrt{\disc})$, and the quadratic subfields of the compositum of linearly disjoint
fields with groups $S_5$ or $S_4$ are generated by products of the square roots of their discriminants.
\textup{(4)} $P_{13}$ is irreducible modulo $3$, and
$P_{11}=(X^2+60X+11^3)(X^2-44X+11^3)(X^2+44X+11^3)^3$.
\end{computation}

\subsection{Frobenius tori}\label{ss:tori}
The Galois groups give the multiplicative independence of the Frobenius eigenvalues.

\begin{proposition}[Tori of rank six]\label{prop:torus}
Let $p\in\{13,17,23,37,43\}$ and let $\alpha_i$, $p^3/\alpha_i$ $(1\le i\le5)$ be the roots of $P_p$.
\begin{enumerate}
\item The numbers $\beta_i=\alpha_i^2/p^3$ $(1\le i\le5)$ and $p$ are multiplicatively independent.
\item For every $n\ge1$ the $n$-th powers of the ten roots of $P_p$ are distinct.
\item For every prime $\ell\ne p$ the identity component of the Zariski closure of
 $\{\rho_\ell(F_p)^n:n\in\ZZ\}$ is a maximal torus of $\GSp(W_\ell)$.
\end{enumerate}
Consequently, for every prime $\ell$, the group $G_\ell^\circ$ contains a maximal torus $T_\ell$ of
$\GSp(W_\ell)$; the ten weights of $T_\ell$ on $W_\ell\otimes\Qlbar$ are distinct.
\end{proposition}
\begin{proof}
(1) Let $\Lambda=\{m\in\ZZ^5:\prod_i\beta_i^{m_i}\text{ is a root of unity}\}$. An element of the Galois group
$\mathcal W$ of $P_p$ maps $\beta_i$ to $\beta_j^{\pm1}$, and all signed permutations occur
(\cref{comp:galois}); so $\Lambda$ is stable under signed permutations. If $m\in\Lambda$ and $m_1\ne0$,
changing the sign of the first coordinate and subtracting gives $2m_1e_1\in\Lambda$: $\beta_1$ is a root of
unity, so $|\alpha_1|_v^2=|p^3|_v$ for every absolute value $v$ of $\Qbar$. Applying this to a place above $p$
and to all conjugates of $\alpha_1$, which are all the roots of the irreducible polynomial $P_p$, every root of
$P_p$ has $p$-adic valuation $\frac32$, and $p$ divides $w_1(p)$. This contradicts \cref{comp:frob}(e). Hence
$\Lambda=0$. If $p^a\prod\beta_i^{m_i}$ is a root of unity, taking complex absolute values, where
$|\beta_i|=1$, gives $a=0$, and then $m=0$.

(2) An equality $\alpha_i^n=\alpha_j^n$ with $i\ne j$, $\alpha_i^n=(p^3/\alpha_j)^n$, or
$\alpha_i^n=(p^3/\alpha_i)^n$ gives $(\beta_i\beta_j^{-1})^n=1$, $(\beta_i\beta_j)^n=1$ or $\beta_i^n=1$,
against~(1).

(3) By~(2), $\rho_\ell(F_p)$ has ten distinct eigenvalues and is diagonalisable over $\Qlbar$. The Zariski
closure of the group it generates is a diagonalisable group whose character group is the subgroup of
$\Qbar^\times$ generated by the eigenvalues; this subgroup has rank six by~(1), since $\alpha_i^2=\beta_ip^3$.
Its identity component is a torus of dimension six, the rank of $\GSp_{10}$.

The consequence follows by taking $p=13$ if $\ell\ne13$ and $p=17$ if $\ell=13$: a connected subgroup of the
Zariski closure of a subgroup of $\rho_\ell(\GQ)$ lies in $G_\ell^\circ$. The weights of a maximal torus of
$\GSp_{10}$ in the standard representation are distinct.
\end{proof}

\section{Semisimplicity and the shape of the monodromy groups}\label{sec:structure}

\begin{theorem}[Structure at every prime]\label{thm:A}
Let $\ell$ be a prime.
\begin{enumerate}
\item The representation $W_\ell$ of $\GQ$ is semisimple.
\item There are an integer $h_\ell\ge1$, integers $g_1,\dots,g_{h_\ell}\ge1$ with $g_1+\dots+g_{h_\ell}=5$, and
 an orthogonal decomposition into absolutely irreducible, pairwise non-isomorphic subrepresentations
 \begin{equation}\label{eq:thmA}
 \begin{gathered}
  W_\ell\otimes\Qlbar=\bigoplus_{i=1}^{h_\ell}D_i,\qquad\dim D_i=2g_i,\\
  \boxed{\;G_\ell=\Bigl\{(A_i)\in\prod_{i=1}^{h_\ell}\GSp(D_i)\ :\ \mu(A_1)=\dots=\mu(A_{h_\ell})\Bigr\}.\;}
 \end{gathered}
 \end{equation}
 In particular $G_\ell$ is connected, and $G_\ell=\GSp_{10}$ if and only if $h_\ell=1$, if and only if $W_\ell$
 is irreducible over $\Ql$.
\item If $\ell\ge5$ then every $g_i$ is at least two: either $h_\ell=1$, or $h_\ell=2$ and
 $W_\ell=D_4\oplus D_6$ with $D_4$, $D_6$ defined over $\Ql$.
 Here and in references to this splitting, the subscripts $4,6$
 indicate dimensions instead of positions in \eqref{eq:thmA}.
\end{enumerate}
\end{theorem}

Part~(3) uses the modularity theorem of Pan~\cite{Pan} for two-dimensional representations. The proof of
\cref{thm:A} uses only the Frobenius polynomials at $p=11,13,17$, so the theorem holds for every rational
fibre of the reciprocal family for which these three primes are good and whose reductions modulo them
coincide with those of $\lift$.
This section proves parts~(1) and~(2) of \cref{thm:A}. The order is: stable subspaces are nondegenerate
(\cref{ss:semisimple}); a connected group of maximal rank acting irreducibly is everything
(\cref{ss:lie}); the prime $3$ (\cref{ss:three}); the summands are stable under the whole Galois group
(\cref{ss:stable}).

\subsection{Stable subspaces are nondegenerate}\label{ss:semisimple}
The determinant of a stable subspace is a character of known shape, and the independence of the Frobenius
eigenvalues then forces the subspace to be a sum of hyperbolic planes.

\begin{lemma}\label{lem:det}
Let $\ell$ be a prime and $D\subset W_\ell\otimes\Qlbar$ a $\GQ$-stable subspace of dimension $d$. Then $d$ is
even, and for every prime $p\notin S_0\cup\{\ell\}$ there is a root of unity $\zeta_p$ with
\begin{equation}\label{eq:det}
 \det(F_p\mid D)=\zeta_p\,p^{3d/2}.
\end{equation}
\end{lemma}
\begin{proof}
The subspace $D$ is defined over a finite extension $E$ of $\Ql$, and $\psi=\det D\colon\GQ\to E^\times$ is a
continuous character, unramified outside $S_0\cup\{\ell\}$ and de~Rham at $\ell$, being a subquotient of a
tensor power of $W_\ell\otimes E$. A de~Rham character of $\Gal(\Qlbar/\Ql)$ coincides with an integral power
$\chi_\ell^{-k}$ of the cyclotomic character on an open subgroup of the inertia group~\cite[Chapter~III]{Serre68}.
So $\psi\chi_\ell^{k}$ has finite image on the inertia group at $\ell$. At a prime $s\ne\ell$ the image of the
inertia group under any continuous character with values in $E^\times$ is finite: the wild inertia group is a
pro-$s$ group, whose image in the group of units of $E$, which has an open pro-$\ell$ subgroup, is finite; and
on the tame quotient, on which a Frobenius element acts by raising to the power $s$, a
character $\theta$ of the abelianised decomposition group satisfies $\theta(\tau)=\theta(\tau^s)$, hence
$\theta(\tau)^{s-1}=1$. By the Kronecker--Weber theorem the abelianisation of $\GQ$ is the product of the
inertia groups $\ZZ_s^\times$; a continuous character which is trivial on almost all of them and of finite
image on the others has finite image. Hence
\[
 \psi=\chi_\ell^{-k}\cdot\epsilon,\qquad\epsilon\ \text{of finite order},\qquad
 \det(F_p\mid D)=p^{k}\,\epsilon(F_p).
\]
The left side is a product of $d$ roots of $P_p$, of absolute value $p^{3d/2}$ in every complex embedding
by \ref{P1}. Therefore $k=3d/2$ and $d$ is even.
\end{proof}

\begin{proposition}[Semisimplicity]\label{prop:semisimple}
Let $\ell$ be a prime. Every $\GQ$-stable subspace $D$ of $W_\ell\otimes\Qlbar$ is nondegenerate for the
pairing, and $W_\ell\otimes\Qlbar=D\oplus D^\perp$. In particular $W_\ell$ is a semisimple representation of
$\GQ$ and $G_\ell$ is a reductive group.
\end{proposition}
\begin{proof}
Let $p=13$ if $\ell\ne13$ and $p=17$ if $\ell=13$, and $F=\rho_\ell(F_p)$. By \cref{prop:torus}(2), $F$ has ten
distinct eigenvalues $\alpha_i$, $\alpha_i'=p^3/\alpha_i$, with eigenlines $L_i$, $L_i'$. Since
$\langle Fx,Fy\rangle=p^3\langle x,y\rangle$, two eigenlines are orthogonal unless the product of their
eigenvalues is $p^3$; as the pairing is perfect, $\langle L_i,L_i'\rangle\ne0$ and $L_i\oplus L_i'$ is a
hyperbolic plane orthogonal to the other eigenlines. The subspace $D$ is stable under $F$, hence a sum of
eigenlines; let $u_i,v_i\in\{0,1\}$ record whether $L_i\subset D$, $L_i'\subset D$. Then $d=\sum_i(u_i+v_i)$ and,
by~\eqref{eq:det},
\[
 \prod_{i=1}^5\alpha_i^{u_i}\Bigl(\frac{p^3}{\alpha_i}\Bigr)^{v_i}=\zeta_p\,p^{3d/2}
 \quad\Longrightarrow\quad
 \prod_{i=1}^5\Bigl(\frac{\alpha_i^2}{p^3}\Bigr)^{u_i-v_i}
 =\zeta_p^2\ p^{3d-3\sum_i(u_i-v_i)-6\sum_iv_i}=\zeta_p^2 ,
\]
where the middle expression is obtained by squaring and the exponent of $p$ vanishes because
$d=\sum_i(u_i+v_i)$. By \cref{prop:torus}(1), $u_i=v_i$ for all $i$. So $D$ is the sum of the hyperbolic planes
$L_i\oplus L_i'$ with $u_i=1$: it is nondegenerate, and $D^\perp$, which is $\GQ$-stable because the pairing is
equivariant up to the character $\chi_\ell^{-3}$, is a complement. A representation whose extension of scalars
to $\Qlbar$ is semisimple is semisimple, and the Zariski closure of a group acting semisimply and faithfully is
reductive.
\end{proof}

\subsection{Connected subgroups of maximal rank}\label{ss:lie}
The following elementary lemma replaces the classification of subgroups of maximal rank.

\begin{lemma}\label{lem:maxrank}
Let $V$ be a symplectic space of dimension $2g$ over an algebraically closed field of characteristic zero and
$H\subset\GSp(V)$ a connected closed subgroup which contains a maximal torus $T$ of $\GSp(V)$ and acts
irreducibly on $V$. Then $H\supset\Sp(V)$.
\end{lemma}
\begin{proof}
Let $\Omega=\{\pm e_1,\dots,\pm e_g\}$ be the set of weights of $T\cap\Sp(V)$ on $V$ and $\Phi$ the root system
of $\Sp(V)$, of type $C_g$: its elements are the differences $\omega'-\omega$ of two distinct weights
$\omega,\omega'\in\Omega$, and each root space $\mathfrak g_\alpha$ is a line. For a root $\alpha$ and a weight
$\omega$ such that $\omega+\alpha$ is a weight, $\mathfrak g_\alpha$ maps the weight line $V_\omega$ onto
$V_{\omega+\alpha}$. The Lie algebra $\mathfrak h$ of $H$ is stable under $T$, so
$\mathfrak h\cap\mathfrak{sp}(V)=\mathfrak t\oplus\bigoplus_{\alpha\in\Phi'}\mathfrak g_\alpha$ for a subset
$\Phi'\subset\Phi$. Consider the directed graph on $\Omega$ with an edge $\omega\to\omega'$ whenever
$\omega'-\omega\in\Phi'$. The sum of the weight lines that can be reached from a given $\omega$ is stable under
$\mathfrak h$, hence under $H$; by irreducibility every weight can be reached from every other. Let
$\omega=\omega_0\to\omega_1\to\dots\to\omega_k=\omega'$ be a path without repeated vertices. By induction on
$k$, $\omega_{k-1}-\omega_0\in\Phi'$; also $\omega_k-\omega_{k-1}\in\Phi'$, and the sum $\omega_k-\omega_0$ of
these two roots is a root. In a semisimple Lie algebra
$[\mathfrak g_\alpha,\mathfrak g_\beta]=\mathfrak g_{\alpha+\beta}$ whenever $\alpha,\beta,\alpha+\beta$ are
roots; as $\mathfrak h$ is a Lie algebra, $\omega_k-\omega_0\in\Phi'$. Hence $\Phi'=\Phi$,
$\mathfrak h\supset\mathfrak{sp}(V)$ and $H\supset\Sp(V)$.
\end{proof}

\subsection{The prime 3}\label{ss:three}
At $\ell=3$ two Frobenius polynomials give irreducibility on every open subgroup.

\begin{proposition}\label{prop:three}
$G_3=\GSp_{10}$, and the image of $\GQ$ in $\GSp(W_3)$ is open. More generally, for every prime $\ell$ with
$G_\ell=\GSp_{10}$ the image $\Gamma_\ell=\rho_\ell(\GQ)$ is open in $\GSp(W_\ell)(\Ql)$.
\end{proposition}
\begin{proof}
Let $H\subset\GQ$ be an open subgroup and $n\ge1$ with $F_{13}^n,F_{11}^n\in H$ for suitable Frobenius
elements.

\emph{Irreducibility over $\QQ_3$.} Since $P_{13}$ is irreducible modulo $3$ (\cref{comp:galois}(4)), its roots
generate the unramified extension of degree ten of $\QQ_3$ and are permuted transitively by its Galois group.
The $n$-th powers of the roots are distinct (\cref{prop:torus}(2)) and permuted transitively by the same group,
so the characteristic polynomial of $\rho_3(F_{13})^n$ is irreducible over $\QQ_3$. Hence $W_3$ is an
irreducible representation of $H$ over $\QQ_3$, and $\Delta=\End_H(W_3)$ is a division algebra.

\emph{Absolute irreducibility.} The factor $X^2+60X+11^3$ of $P_{11}$ has discriminant $-4\cdot431$, and
$-431\equiv1$ modulo $3$ is a square in $\QQ_3$: the factor has two roots in $\QQ_3$. One of them, $\alpha$, is an
$11$-adic unit, because $11\nmid60$, and the other nine roots of $P_{11}$ have $11$-adic valuations $1$, $2$ or
$3$. So $\alpha^n$ is a simple eigenvalue of $\rho_3(F_{11})^n$, with an eigenline defined over $\QQ_3$. Every
element of $\Delta$ commutes with $\rho_3(F_{11})^n$ and preserves this line; this gives a homomorphism of
$\QQ_3$-algebras $\Delta\to\QQ_3$, injective because $\Delta$ is a division algebra. Hence $\Delta=\QQ_3$ and
$W_3$ is absolutely irreducible as a representation of $H$.

\emph{Conclusion.} Applying this to $H=\rho_3^{-1}(G_3^\circ)$ shows that $G_3^\circ$ acts irreducibly on
$W_3\otimes\overline{\QQ}_3$. It contains a maximal torus by \cref{prop:torus}. By \cref{lem:maxrank},
$G_3^\circ\supset\Sp_{10}$; the multiplier $\chi_3^{-3}$ has infinite image, so $G_3=\GSp_{10}$.

\emph{Openness.} Let $G_\ell=\GSp_{10}$. The Lie algebra $\mathfrak l$ of the compact $\ell$-adic Lie group
$\Gamma_\ell$ is stable under the adjoint action of $\Gamma_\ell$, hence of its Zariski closure: it is an ideal
of $\mathfrak{gsp}_{10}=\mathfrak{sp}_{10}\oplus\Ql$. If it did not contain $\mathfrak{sp}_{10}$, it would lie in
the centre, the image of $\Gamma_\ell$ in the adjoint group would be finite, and $\Gamma_\ell$ would not be
Zariski dense in $\GSp_{10}$. The multiplier $\chi_\ell^{-3}$ has open image in $\ZZ_\ell^\times$. Hence
$\mathfrak l=\mathfrak{gsp}_{10}$ and $\Gamma_\ell$ is open.
\end{proof}

\subsection{The summands are stable}\label{ss:stable}
It remains to show that $G_\ell$ does not permute the irreducible summands of $G_\ell^\circ$. This is the only
step of the proof of \cref{thm:A}(2) that transfers information from the prime $3$ to another prime.

\begin{lemma}\label{lem:measure}
Let $\ell'$ be a prime with $G_{\ell'}=\GSp_{10}$ and $Z\subsetneq\GSp_{10}$ a Zariski closed subset stable
under conjugation. Then the set of primes $p\notin S_0\cup\{\ell'\}$ with $\rho_{\ell'}(F_p)\in Z$ has natural
density zero.
\end{lemma}
\begin{proof}
The image $\Gamma_{\ell'}$ is open in $\GSp_{10}(\QQ_{\ell'})$ by \cref{prop:three}, and $Z\cap\Gamma_{\ell'}$
is a closed subset of Haar measure zero, since $Z$ has smaller dimension than the connected group $\GSp_{10}$.
The assertion is then the Chebotarev density theorem for infinite extensions unramified outside a finite set,
applied to the closed conjugation-stable set $Z\cap\Gamma_{\ell'}$, whose boundary has measure
zero~\cite[Chapter~I, Section~2.2, Corollary~2]{Serre68}; see also~\cite[Section~4.1]{SerreChebotarev}.
\end{proof}

\begin{proposition}\label{prop:stable}
Let $\ell$ be a prime and let $W_\ell\otimes\Qlbar=\bigoplus_{i=1}^hD_i$ be the decomposition into irreducible
representations of $G_\ell^\circ$. Then the $D_i$ are pairwise non-isomorphic, each $D_i$ is stable under
$\GQ$, the decomposition is orthogonal, and
$G_\ell=\{(A_i)\in\prod_i\GSp(D_i):\mu(A_1)=\dots=\mu(A_h)\}$.
\end{proposition}
\begin{proof}
The torus $T_\ell\subset G_\ell^\circ$ of \cref{prop:torus} has ten distinct weights on $W_\ell\otimes\Qlbar$, so
the decomposition is unique and its summands are pairwise non-isomorphic; the group $G_\ell$ permutes them.

\emph{No permutation.} Suppose that some element of $\rho_\ell(\GQ)$ induces a nontrivial permutation. The set
$\mathcal C\subset\GQ$ of elements inducing a nontrivial permutation is open, closed, stable under conjugation
and nonempty, so the set of primes $p$ with $F_p\in\mathcal C$ has positive density by Chebotarev's theorem. Let
$\tau\in\mathcal C$, $g=\rho_\ell(\tau)$, and let $D_1,gD_1,\dots,g^{m-1}D_1$ be a cycle of length $m\ge2$ of the
permutation. Then $g^m$ stabilises $D_1$ and $gD_1$, and its restriction to $gD_1$ is conjugate by $g$ to its
restriction to $D_1$; so $g^m$, and hence $g^N$ for $N=10!$, has a repeated eigenvalue. The discriminant of
the characteristic polynomial of $g^N$ is a polynomial in the coefficients of the characteristic polynomial of
$g$; it defines a conjugation-stable Zariski closed subset $Z$ of $\GSp_{10}$, proper because a generic element
of a maximal torus has distinct $N$-th powers of eigenvalues. For $p$ with $F_p\in\mathcal C$ the polynomial
$P_p$ satisfies this condition, hence $\rho_3(F_p)\in Z$. This contradicts \cref{lem:measure} with $\ell'=3$.

\emph{Orthogonality.} Each $D_i$ is therefore $\GQ$-stable, hence nondegenerate by \cref{prop:semisimple}; the
pairing induces a $G_\ell^\circ$-equivariant map from $D_i$ to the dual of $D_j$ twisted by the multiplier,
which is isomorphic to $D_j$; for $i\ne j$ this map is zero. So the decomposition is orthogonal and $G_\ell$ is
contained in the group $G(D)$ of the statement.

\emph{Equality.} The group $G(D)$ is connected, being an extension of $\Gm$ by $\prod_i\Sp(D_i)$, and $T_\ell$
is a maximal torus of it. The Lie algebra of $G_\ell^\circ$ is stable under $T_\ell$; the roots of
$\prod_i\Sp(D_i)$ with respect to $T_\ell$ are distinct characters; and $G_\ell^\circ$ acts irreducibly on each
$D_i$. The argument of \cref{lem:maxrank}, applied in each $D_i$ to the root spaces of $\Sp(D_i)$ contained in
the Lie algebra of $G_\ell^\circ$, shows that this Lie algebra contains $\bigoplus_i\mathfrak{sp}(D_i)$. Hence
$G_\ell^\circ\supset\prod_i\Sp(D_i)$, and since the multiplier is surjective, $G_\ell^\circ=G(D)=G_\ell$.
\end{proof}

\begin{lemma}\label{lem:descent}
Let $\ell$ be a prime.
\begin{enumerate}
\item If $W_\ell$ is irreducible over $\Ql$, then it is absolutely irreducible.
\item If $h_\ell\ge2$, there is a nonzero proper $\GQ$-stable subspace $D_0\subset W_\ell$, defined over
 $\Ql$, nondegenerate, of dimension $2$ or $4$; for every $p\notin S_0$ the polynomial $R_p$ has a monic factor
 of degree $\frac12\dim D_0$ with coefficients in $\Zl$.
\item If the dimensions of the summands $D_i$ of \cref{prop:stable} are pairwise distinct, every $D_i$ is
 defined over $\Ql$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The division algebra $\Delta=\End_{\GQ}(W_\ell)$ acts $\Ql$-linearly on $D_{\dR}(W_\ell)$, by functoriality,
and preserves its filtration; it acts on $\operatorname{gr}^0D_{\dR}(W_\ell)$, which has dimension one by
\ref{P3}. This gives an injective homomorphism of $\Ql$-algebras $\Delta\to\Ql$. So $\Delta=\Ql$, and a
semisimple representation with scalar commutant is absolutely irreducible.

(3) The group $\Gal(\Qlbar/\Ql)$ acts on $W_\ell\otimes\Qlbar$ through the second factor, commuting with $\GQ$;
it permutes the summands $D_i$, which are the isotypic components, preserving dimensions. If the dimensions are
distinct each $D_i$ is stable, hence defined over $\Ql$.

(2) By~(1), $W_\ell$ is reducible over $\Ql$; let $D_0$ be a proper nonzero stable subspace over $\Ql$. By
\cref{prop:semisimple} it is nondegenerate and $D_0^\perp$ is a stable complement; replacing $D_0$ by
$D_0^\perp$ if necessary, $\dim D_0\le5$, and the dimension is even by \cref{lem:det}. For $p\notin S_0$,
$p\ne\ell$, the restriction of $F_p$ to $D_0$ is a symplectic similitude of multiplier $p^3$, so its
characteristic polynomial is $X^{d/2}r(X+p^3/X)$ with $d=\dim D_0$ and $r\in\Ql[Y]$ monic of degree $d/2$, as in
the proof of \ref{P2}, and $r$ divides $R_p$; its roots are algebraic integers, so $r\in\Zl[Y]$. For $p=\ell$
the same argument applies to the crystalline Frobenius on $D_{\cris}(D_0)\subset D_{\cris}(W_\ell)$, which is a
symplectic similitude of multiplier $\ell^3$ with characteristic polynomial dividing $P_\ell$ by \ref{P1}.
\end{proof}

\begin{proof}[Proof of \cref{thm:A}\textup{(1), (2)}]
Part~(1) is \cref{prop:semisimple}. Part~(2) is \cref{prop:stable}, with $h_\ell=h$ and $2g_i=\dim D_i$; the
summands are absolutely irreducible representations of $\GQ$ because $G_\ell=G(D)$ acts irreducibly on each
$D_i$. The group $G(D)$ equals $\GSp_{10}$ exactly when $h_\ell=1$, and by \cref{lem:descent}(1) this holds
exactly when $W_\ell$ is irreducible over $\Ql$.
\end{proof}

\section{Exclusion of planes and tests for full monodromy}\label{sec:full}

\subsection{Eliminating two-dimensional constituents}
A proper subrepresentation at one prime cannot be transported to a prime
with full monodromy. Combined with modularity in dimension two, this
observation excludes planes.
\begin{proposition}[No companion]\label{prop:nocomp}
Let $\ell,\ell'$ be primes with $h_{\ell'}=1$, let $\iota\colon\Qlbar\to\overline{\QQ}_{\ell'}$ be an isomorphism
of fields, and let $D\subset W_\ell\otimes\Qlbar$ be a $\GQ$-stable subspace of dimension $d$ with $0<d<10$.
There is no continuous representation $D'\colon\GQ\to\GL_d(\overline{\QQ}_{\ell'})$, unramified outside a
finite set of primes, with
\begin{equation}\label{eq:companion}
 \det(X-D'(F_p))=\iota\det(X-F_p\mid D)\qquad\text{for all but finitely many }p .
\end{equation}
\end{proposition}
\begin{proof}
Suppose $D'$ exists. For almost all $p$ the polynomial $\det(X-F_p\mid D)$ divides $P_p$ in $\Qlbar[X]$; applying
$\iota$, which fixes $P_p\in\ZZ[X]$, the polynomial $\det(X-D'(F_p))$ divides
$P_p=\det(X-\rho_{\ell'}(F_p))$. Divisibility of one monic polynomial by another is the vanishing of the
remainder of the Euclidean division, a polynomial condition on the coefficients. The Frobenius elements $F_p$,
$p$ outside a finite set, are dense in the Galois group of the maximal extension unramified outside that set,
so by continuity
\[
 \det(X-D'(\tau))\ \text{divides}\ \det(X-\rho_{\ell'}(\tau))\qquad\text{for all }\tau\in\GQ,
\]
and the same holds for all elements $(A,B)$ of the Zariski closure $\mathbf H\subset\GSp_{10}\times\GL_d$ of the
image of $(\rho_{\ell'},D')$: $\det(X-B)$ divides $\det(X-A)$. The first projection maps $\mathbf H$ onto
$G_{\ell'}=\GSp_{10}$. Let $\mathfrak h$ be the Lie algebra of $\mathbf H$ and
$\mathfrak k=\mathfrak h\cap(\mathfrak{gsp}_{10}\times0)$, the kernel of the second projection. Its image in
$\mathfrak{gsp}_{10}$ is an ideal of $\mathrm{pr}_1(\mathfrak h)=\mathfrak{gsp}_{10}$. If this ideal did not
contain $\mathfrak{sp}_{10}$ it would be central, and the Lie algebra $\mathrm{pr}_2(\mathfrak h)\cong\mathfrak
h/\mathfrak k$, a subalgebra of $\mathfrak{gl}_d$, would have $\mathfrak{sp}_{10}$ as a quotient; a Levi
subalgebra of it would then contain a copy of $\mathfrak{sp}_{10}$, which has no nonzero representation of
dimension $d<10$. Hence $\mathfrak k\supset\mathfrak{sp}_{10}\times0$ and $\mathbf H\supset\Sp_{10}\times\{1\}$. For
$A\in\Sp_{10}$ the polynomial $\det(X-1)=(X-1)^d$ then divides $\det(X-A)$: every element of $\Sp_{10}$ has the
eigenvalue $1$, which is absurd.
\end{proof}

\begin{proposition}[No planes]\label{prop:planes}
Let $\ell\ge5$. There is no $\GQ$-stable subspace of dimension two in $W_\ell\otimes\Qlbar$.
\end{proposition}
\begin{proof}
Let $D$ be such a plane. It is irreducible, since a stable line would have odd dimension, against
\cref{lem:det}. It is nondegenerate (\cref{prop:semisimple}), so $\det D=\chi_\ell^{-3}$ and $D$ is odd. It is
de~Rham at $\ell$, and since $D\cong D^\vee\otimes\chi_\ell^{-3}$ its two Hodge--Tate weights are exchanged by
$w\mapsto3-w$, which has no integral fixed point: they are $\{0,3\}$ or $\{1,2\}$, in particular distinct. It is
unramified outside $S_0\cup\{\ell\}$. By the theorem of Pan~\cite{Pan} (Theorem~1.0.4 there together with the earlier results recalled in its
introduction), which for $\ell\ge5$ completes the proof of the Fontaine--Mazur conjecture for odd irreducible
two-dimensional representations of $\GQ$ with distinct Hodge--Tate weights, there are a cuspidal eigenform $f$
and a character $\psi$ with
$D\cong\rho_{f,\lambda}\otimes\psi$, where $\rho_{f,\lambda}$ is the $\lambda$-adic representation attached to $f$ by
Deligne. The character $\psi$ occurs in $\rho_{f,\lambda}^\vee\otimes D$; it is de~Rham and unramified outside a
finite set, hence of the form $\chi_\ell^{j}\epsilon$ with $\epsilon$ of finite order, as in the proof of
\cref{lem:det}. Let $\lambda'$ be a place above $3$ of the number field generated by the coefficients of $f$ and the values of
$\epsilon$. The representation $\rho_{f,\lambda'}\otimes\chi_3^{j}\epsilon$ is continuous, unramified outside a
finite set, and has the same characteristic polynomials of Frobenius as $D$ under an isomorphism $\iota$
compatible with the embeddings of that number field. This contradicts \cref{prop:nocomp} with $\ell'=3$
(\cref{prop:three}).
\end{proof}

\begin{proof}[Proof of \cref{thm:A}\textup{(3)}]
By \cref{prop:planes} every $g_i$ is at least two. The partitions of $5$ into parts $\ge2$ are $5$ and $2+3$.
In the second case the two summands have different dimensions and are defined over $\Ql$ by
\cref{lem:descent}(3).
\end{proof}

\begin{corollary}\label{cor:rows}
Every nondegenerate reciprocal tuple over $\QQ$ with unit slopes
and the same ordered reductions as \eqref{eq:lift} at $11,13,17$
satisfies \cref{thm:A}, with its own finite bad set, and has full
algebraic monodromy at $3$.
\end{corollary}
\begin{proof}
The ranks and filtrations are constant on the connected open
reciprocal family by smooth proper base change and Hodge theory.
The two projectors descend by the same sign computation in \ref{F1}.
At the three specified primes the reductions, including the descended projectors,
coincide. The arguments of \cref{prop:torus,prop:three,prop:stable,prop:planes}
use only those local data, compatibility away from the finite bad set,
and the de Rham property at the coefficient prime.
\end{proof}
\begin{theorem}[Full monodromy]\label{thm:B}
\begin{enumerate}
\item $G_2=G_3=\GSp_{10}$.
\item For every $5\le\ell\le997$, $G_\ell=\GSp_{10}$.
\item The set of primes $\ell$ with $G_\ell=\GSp_{10}$ has natural density one.
\item For every $\ell$ with $h_\ell=1$ the image of $\GQ$ in $\GL(W_\ell)\times\GL(U_\ell)$ is open in the
 group of $\Ql$-points of
 \[
  \mathbf G=\GSp_{10}\times_{\Gm}\GL_2=\{(A,B):\ \mu(A)=\det B\},
 \]
 and $\mathbf G$ is its Zariski closure.
\end{enumerate}
\end{theorem}
\subsection{Finite tests}\label{ss:tests}
For a monic polynomial $f\in\ZZ[Y]$ and a prime $\ell$ let $\mathcal D_\ell(f)$ be the set of degrees of the
monic factors of $f$ in $\Zl[Y]$ other than $1$ and $f$, and $\overline{\mathcal D}_\ell(f)$ the analogous set
for the reduction of $f$ modulo $\ell$. Since a monic factor over $\Zl$ reduces to a monic factor of the same
degree, $\mathcal D_\ell(f)\subset\overline{\mathcal D}_\ell(f)$.

\begin{proposition}[Finite tests]\label{prop:tests}
Let $\ell$ be a prime and $B$ a finite nonempty set of primes not in $S_0$.
\begin{enumerate}
\item If $\{1,2\}\cap\bigcap_{p\in B}\mathcal D_\ell(R_p)=\varnothing$, then $G_\ell=\GSp_{10}$.
\item If $\ell\ge5$ and $2\notin\mathcal D_\ell(R_p)$ for some $p\in B$, then $G_\ell=\GSp_{10}$.
\item Let $\ell\ge11$ be a prime of \cref{tab:frob}. If the slope-one quartic
 $H_\ell(X)=\ell^{-4}R_\ell(\ell X)\bmod\ell$, a polynomial of degree four over $\FF_\ell$, is irreducible,
 then $G_\ell=\GSp_{10}$.
\end{enumerate}
In \textup{(1)} and \textup{(2)} the sets $\mathcal D_\ell$ may be replaced by the larger sets
$\overline{\mathcal D}_\ell$.
\end{proposition}
\begin{proof}
(1) If $h_\ell\ge2$, \cref{lem:descent}(2) gives $e\in\{1,2\}$ and, for every $p\notin S_0$, a monic factor of
degree $e$ of $R_p$ over $\Zl$; so $e\in\mathcal D_\ell(R_p)$ for all $p\in B$. (2) If $h_\ell\ge2$ and $\ell\ge5$
then $W_\ell=D_4\oplus D_6$ over $\Ql$ by \cref{thm:A}(3), and the argument of \cref{lem:descent}(2) applied to
$D_0=D_4$ gives a factor of degree $2$ of every $R_p$. (3) By \cref{comp:frob}(e) the roots of $R_\ell$ have $\ell$-adic valuations $0,1,1,1,1$; so the coefficient
of $Y^{5-i}$ in $R_\ell$ is divisible by $\ell^{i-1}$ for $1\le i\le5$, the coefficient $-w_1(\ell)$ of $Y^4$
is prime to $\ell$, and
$\ell^{-4}R_\ell(\ell X)=\ell X^5+H(X)$ with $H\in\ZZ[X]$ of degree four with leading coefficient prime to
$\ell$, and $H_\ell$ is its reduction. If $H_\ell$ is irreducible, the roots of $R_\ell$ in
$\overline{\QQ}_\ell$ are one root $x_0$ of valuation $0$, which lies in $\Ql$, and four roots of the form
$\ell x$ with $x$ integral and with reductions the four roots of $H_\ell$, conjugate over $\FF_\ell$; these
four roots are conjugate over $\Ql$. So $\mathcal D_\ell(R_\ell)=\{1,4\}$ and the conclusion follows from the
case $p=\ell$ of \cref{lem:descent}(2), as in~(2).
\end{proof}

\begin{proof}[Proof of \cref{thm:B}\textup{(1)}]
$G_3=\GSp_{10}$ is \cref{prop:three}. For $\ell=2$, the coefficients of $X^0,\dots,X^5$ in the translates
$R_{13}(X+6)$ and $R_{17}(X+6)$ have $2$-adic valuations
\[
 (15,13,9,6,2,0)\qquad\text{and}\qquad(15,12,8,6,5,0).
\]
The Newton polygon of the first has the vertices $(0,15),(4,2),(5,0)$, with slopes $-\frac{13}4$ and $-2$; that
of the second has the vertices $(0,15),(2,8),(5,0)$, with slopes $-\frac72$ and $-\frac83$. A segment whose
horizontal length equals the denominator of its slope corresponds to an irreducible factor over $\QQ_2$,
because all roots of an irreducible factor have the same valuation and its constant term has integral
valuation. Hence $R_{13}$ has factors of degrees $4,1$ over $\QQ_2$ and $R_{17}$ has factors of degrees $2,3$:
$\mathcal D_2(R_{13})=\{1,4\}$, $\mathcal D_2(R_{17})=\{2,3\}$, and \cref{prop:tests}(1) applies with
$B=\{13,17\}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}\textup{(2)}]
For each prime $5\le\ell\le997$ start with the quintics $R_p$
at $p=13,17,19,23,29,31,37,41,43,47$ in this order, omitting
$p=\ell$. If the factor degrees modulo $\ell$, with multiplicities,
contain neither a two nor two ones, the prime is accounted for
by \cref{prop:tests}(2). The numbers outstanding after successive
quintics are
\[
  92,\quad52,\quad37,\quad23,\quad17,\quad10,\quad6,\quad3,\quad1,\quad0 .
\]
Here is a division-only recipe for this small check. For each reduction
$R$ set $g=\gcd(R,X^\ell-X)$ and $h=\gcd(R,X^{\ell^2}-X)$.
A quadratic divisor exists exactly when $\deg h>\deg g$,
$\deg g\ge2$, or $\deg\gcd(g,R/g)\ge1$. These alternatives test an
irreducible quadratic, two distinct linear factors, and a repeated
linear factor. The last input, obtained by the trace procedure of
\cref{ss:data} or by \cref{thm:fourlevels}, is
\begin{align*}
 R_{47}(X)={}&X^5-60X^4-473760X^3+26861440X^2\\
 &+39735138560X-314797980672 .
\end{align*}
The last outstanding prime is $139$, where the factors are $X+119$
and $X^4+99X^3+125X^2+105X+41$, the latter irreducible.
\end{proof}

\subsection{Density one}\label{ss:density}
An infinite sequence of test polynomials with linearly disjoint splitting fields is constructed by Chebotarev's
theorem in the images at two auxiliary primes.

\begin{lemma}\label{lem:tester}
Let $L$ be a finite Galois extension of $\QQ$. There is a prime $p\notin S_0$ such that $R_p$ is irreducible with
Galois group $S_5$ and its splitting field $M_p$ satisfies $M_p\cap L=\QQ$.
\end{lemma}
\begin{proof}
Let $\Lambda_0$ be the set of primes $q\ge11$ modulo which $R_{13}$ is irreducible. It is infinite by
Chebotarev's theorem, since the Galois group $S_5$ of $R_{13}$ contains $5$-cycles, and $G_q=\GSp_{10}$ for
$q\in\Lambda_0$ by \cref{prop:tests}(1). Choose distinct primes $a,b\in\Lambda_0$ unramified in $L$.

\emph{The joint image.} The images $\Gamma_a$, $\Gamma_b$ of $\GQ$ are open in $\GSp_{10}(\QQ_a)$ and
$\GSp_{10}(\QQ_b)$ (\cref{prop:three}). Let $\Gamma\subset\Gamma_a\times\Gamma_b$ be the image of
$(\rho_a,\rho_b)$ and $N_a=\{x\in\Gamma_a:(x,1)\in\Gamma\}$, $N_b=\{y\in\Gamma_b:(1,y)\in\Gamma\}$. By
Goursat's lemma $\Gamma_a/N_a\cong\Gamma_b/N_b$. This profinite group has an open pro-$a$ subgroup and an open
pro-$b$ subgroup, because $\Gamma_a$ and $\Gamma_b$ do; their intersection is open and trivial, so the group is
finite. Hence $N_a$ and $N_b$ are open and $\Gamma\supset N_a\times N_b$.

\emph{Two open conditions.} Fix a symplectic basis of $W_a$ and let $n$ be so large that $N_a$ contains all
$g\in\Sp_{10}(\ZZ_a)$ congruent to $1$ modulo $a^n$. Let $K$ be the unramified extension of degree five of
$\QQ_a$, $u$ a unit of $K$ whose residue class generates $\FF_{a^5}$, and $A\in\GL_5(\ZZ_a)$ the matrix of
multiplication by $\lambda=1+a^nu$ in a basis of the ring of integers of $K$. Then
$g_a=\operatorname{diag}(A,{}^t\!A^{-1})$ lies in $N_a$, its eigenvalues are the conjugates of $\lambda$ and of
$\lambda^{-1}$, and the quintic attached to it as in \ref{P2} is the characteristic polynomial of
$\lambda+\lambda^{-1}$. Since
$a^{-2n}(\lambda+\lambda^{-1}-2)=u^2(1+a^nu)^{-1}$ has the residue class $u^2$, which generates $\FF_{a^5}$
(otherwise $u^2\in\FF_a$ and $u\in\FF_{a^2}\cap\FF_{a^5}=\FF_a$), this quintic is irreducible over $\QQ_a$. The
coefficients of the quintic are continuous functions on $\GSp_{10}(\QQ_a)$, and irreducibility of a separable
polynomial over $\QQ_a$ is an open condition by Krasner's lemma; so there is an open neighbourhood $O_a$ of
$g_a$ in $N_a$ on which the quintic is irreducible over $\QQ_a$.

At $b$, let $K'=\QQ_b(\sqrt b)\times\QQ_b^3$ and $u'=(1+\sqrt b,2,3,4)$, and define $g_b\in N_b$ in the same way
from the multiplication by $\lambda'=1+b^nu'$ on the maximal order of $K'$. The quintic of $g_b$ has the roots
$\lambda'_j+\lambda_j'^{-1}$ in the components, and
$b^{-2n}(\lambda'_j+\lambda_j'^{-1}-2)=u_j'^2(1+b^nu'_j)^{-1}\equiv u_j'^2$ modulo $b^n$. These numbers are
congruent to $(1+\sqrt b)^2=1+b+2\sqrt b$ and its conjugate $1+b-2\sqrt b$ in $\QQ_b(\sqrt b)$, and to $4$,
$9$, $16$ in $\QQ_b$. The first two are not in $\QQ_b$, since their coefficient of $\sqrt b$ is congruent to
$\pm2$ modulo $b^{n-1}$, and they are exchanged by the Galois group of $\QQ_b(\sqrt b)$; the residue classes
$1,4,9,16$ are distinct because $b\ge11$. So the quintic is separable, with three roots in $\QQ_b$ and two
conjugate roots generating the ramified extension $\QQ_b(\sqrt b)$. By Krasner's lemma the same holds on an open neighbourhood $O_b$ of $g_b$ in
$N_b$: three roots in $\QQ_b$ and two roots generating $\QQ_b(\sqrt b)$.

\emph{The prime $p$.} The set of $\tau\in\GQ$ with $(\rho_a(\tau),\rho_b(\tau))\in O_a\times O_b$ is open and
nonempty, since $O_a\times O_b\subset\Gamma$. By Chebotarev's theorem it contains a Frobenius element $F_p$ for
infinitely many primes $p$; take $p\notin S_0\cup\{a,b\}$. Then $R_p$, which is the quintic of $\rho_a(F_p)$ and
of $\rho_b(F_p)$, is irreducible over $\QQ_a$, hence over $\QQ$, and its Galois group contains a $5$-cycle; over
$\QQ_b$ it has three rational roots and two roots generating a ramified quadratic extension, so the inertia
group at a place of $M_p$ above $b$ is generated by a transposition. A transitive subgroup of $S_5$ containing a
transposition is $S_5$. Finally $M_p\cap L$ is unramified at $b$, so the transposition fixes it; the normal
subgroup $\Gal(M_p/M_p\cap L)$ of $S_5$ contains a transposition and is therefore $S_5$. Hence $M_p\cap L=\QQ$.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}\textup{(3)}]
By \cref{lem:tester} there are primes $p_1,p_2,\dots$ such that each $R_{p_k}$ has Galois group $S_5$ and
$M_{p_k}$ is linearly disjoint from the compositum of $M_{p_1},\dots,M_{p_{k-1}}$. For every $n$ the Galois group
of the compositum of $M_{p_1},\dots,M_{p_n}$ is $S_5^n$, and by Chebotarev's theorem the set of primes $\ell$
modulo which none of $R_{p_1},\dots,R_{p_n}$ is irreducible has density $(1-\frac{24}{120})^n=(\frac45)^n$. If
$R_{p_k}$ is irreducible modulo $\ell$ and $\ell\ne p_k$, then $G_\ell=\GSp_{10}$ by \cref{prop:tests}(1). So the
upper density of the set of primes $\ell$ with $G_\ell\ne\GSp_{10}$ is at most $(\frac45)^n$ for every $n$.
\end{proof}

\section{The joint monodromy with the elliptic factor}\label{sec:joint}

\begin{proof}[Proof of \cref{thm:B}\textup{(4)}]
Let $h_\ell=1$. The elliptic curve $E$ has no complex multiplication: its Frobenius polynomials at the ordinary
primes $11$ and $13$, $X^2-4X+11$ and $X^2-2X+13$, generate the different fields $\QQ(\sqrt{-7})$ and
$\QQ(\sqrt{-3})$. By Serre's theorem~\cite{SerreOpen} the Zariski closure of the image of $\GQ$ in
$\GL(U_\ell)$ is $\GL_2$. The determinant of $U_\ell=H^1(E)(-1)$ is $\chi_\ell^{-3}$, the multiplier of
$W_\ell$; so the image of $\GQ$ in $\GL(W_\ell)\times\GL(U_\ell)$ lies in $\mathbf G(\Ql)$. Let $\mathbf H$ be
its Zariski closure and $\mathfrak h$ its Lie algebra. The derived algebra $[\mathfrak h,\mathfrak h]$ is a
subalgebra of $\mathfrak{sp}_{10}\times\mathfrak{sl}_2$ which projects onto both factors; the kernel of its
projection to one factor is an ideal of the other, and since the two simple algebras are not isomorphic,
$[\mathfrak h,\mathfrak h]=\mathfrak{sp}_{10}\times\mathfrak{sl}_2$. So
$\mathbf H\supset\Sp_{10}\times\SL_2$; as the common multiplier has infinite image, $\mathbf H=\mathbf G$. The
openness of the image is proved as in \cref{prop:three}: its Lie algebra is an ideal of the Lie algebra
$\mathfrak{sp}_{10}\oplus\mathfrak{sl}_2\oplus\Ql$ of $\mathbf G$. If it did not contain $\mathfrak{sp}_{10}$
(respectively $\mathfrak{sl}_2$), the image of $\GQ$ in the adjoint group of $\Sp_{10}$ (respectively of
$\SL_2$) would be finite, against the Zariski density. So it contains
$\mathfrak{sp}_{10}\oplus\mathfrak{sl}_2$, and since the multiplier has open image it is the whole Lie algebra.
\end{proof}
\section{Irreducibility of the Frobenius polynomials}\label{sec:generic}

\begin{theorem}[Generic irreducibility]\label{thm:D}
The set of primes $p$ for which $P_p$ is irreducible over $\QQ$ has natural density one. More precisely, for
every Galois number field $K$ and every conjugacy class $c$ of $\Gal(K/\QQ)$, the polynomial $P_p$ is
irreducible for a set of primes of density one among the primes $p$ unramified in $K$ with Frobenius class $c$.
\end{theorem}
\Cref{thm:D} is proved here by the method of Chavdarov~\cite{Chavdarov}: an integer polynomial that is
irreducible modulo one prime is irreducible, and for infinitely many primes $\ell$ the reduction modulo $\ell$
of the Galois image is large. The second fact comes from \cref{thm:B}(3) and Larsen's theorem.

\subsection{Elements with irreducible characteristic polynomial}\label{ss:count}
The proportion of such elements in every coset of the symplectic group is bounded below.

\begin{lemma}\label{lem:count}
Let $\ell\ge3$ be a prime, $V$ a symplectic space of dimension $10$ over $\FF_\ell$ and
$\mu\in\FF_\ell^\times$. Among the elements of $\GSp(V)$ of multiplier $\mu$, the proportion of those whose
characteristic polynomial is irreducible over $\FF_\ell$ is at least $\frac1{11}$.
\end{lemma}
\begin{proof}
Let $k=\FF_\ell$, $k_5=\FF_{\ell^5}$, $k_{10}=\FF_{\ell^{10}}$ and $\sigma(x)=x^{\ell^5}$, the generator of
$\Gal(k_{10}/k_5)$. The set $X_\mu=\{x\in k_{10}^\times:x\sigma(x)=\mu\}$ is a fibre of the norm
$k_{10}^\times\to k_5^\times$, which is surjective, so $\#X_\mu=\ell^5+1$. An element of $X_\mu$ lying in a
proper subfield of $k_{10}$ lies in $k_5$, where $x^2=\mu$, or in $\FF_{\ell^2}$, where
$x^{\ell+1}=x^{\ell^5+1}=\mu$; there are at most $2+(\ell+1)$ such elements. So at least $\ell^5-\ell-2$
elements of $X_\mu$ have degree ten over $k$; their minimal polynomials are irreducible of degree ten, and each
has ten roots in $X_\mu$. This gives at least $(\ell^5-\ell-2)/10$ polynomials.

Let $f$ be one of them and $x$ a root. Choose $\delta\in k_{10}^\times$ with $\sigma(\delta)=-\delta$. On the
$k$-vector space $k_{10}$ the form $\langle u,v\rangle=\Tr_{k_{10}/k}(\delta\,u\,\sigma(v))$ is nondegenerate and
alternating, since $\delta u\sigma(u)$ has trace zero to $k_5$; and
$\langle xu,xv\rangle=\Tr(\delta x\sigma(x)u\sigma(v))=\mu\langle u,v\rangle$. So multiplication by $x$ is an
element $g$ of the general symplectic group of this space, of multiplier $\mu$ and characteristic polynomial
$f$; transporting by an isometry with $V$ gives such an element in $\GSp(V)$. The commutant of $g$ in
$\End_k(V)$ is the field $k[g]\cong k_{10}$, on which the adjunction for the form induces the automorphism
$g\mapsto\mu g^{-1}$, that is $\sigma$; so the centraliser of $g$ in $\Sp(V)$ is $\{y\in
k_{10}^\times:y\sigma(y)=1\}$, of order $\ell^5+1$, and the conjugacy class of $g$ under $\Sp(V)$ has
$\#\Sp(V)/(\ell^5+1)$ elements, all of multiplier $\mu$ and characteristic polynomial $f$. Classes belonging to
different $f$ are disjoint. The number of elements of multiplier $\mu$ is $\#\Sp(V)$, so the proportion is at
least
\[
 \frac{\ell^5-\ell-2}{10}\cdot\frac1{\ell^5+1}\ \ge\ \frac{238}{2440}\ >\ \frac1{11}\qquad(\ell\ge3). \qedhere
\]
\end{proof}

\subsection{Large images modulo \texorpdfstring{$\ell$}{l}}\label{ss:larsen}
Larsen's theorem provides the primes at which the image is as large as possible.

\begin{proposition}\label{prop:larsen}
There is an infinite set $\Sigma$ of primes $\ell$ such that $W_\ell$ contains a $\Zl$-lattice $L_\ell$, stable
under $\GQ$, on which a multiple of the pairing is perfect, and the image of $\GQ$ in
$\GSp(L_\ell/\ell L_\ell)$ contains $\Sp(L_\ell/\ell L_\ell)\cong\Sp_{10}(\FF_\ell)$.
\end{proposition}
\begin{proof}
The representations $W_\ell$ form a compatible system of semisimple representations (\ref{P1},
\cref{prop:semisimple}). By~\cite[Theorem~3.17]{Larsen} there is a set of primes $\ell$ of Dirichlet density one
for which $\Gamma_\ell^{\mathrm{sc}}$ is a hyperspecial maximal compact subgroup of
$G_\ell^{\mathrm{sc}}(\Ql)$, where $G_\ell^{\mathrm{sc}}$ is the simply connected cover of the derived group
of $G_\ell$ and $\Gamma_\ell^{\mathrm{sc}}$ is the preimage of the
projective image in the semisimple quotient. Intersect this set with the full
monodromy primes of \cref{thm:B}(3) and omit $\ell<5$. The resulting $\Sigma$
has Dirichlet density one. For $\ell\in\Sigma$, let $H$ be the preimage of the
projective image of $\Gamma_\ell$ in $\Sp(W_\ell)(\Ql)$. The hyperspecial property
gives $H=\Sp(L_\ell)$ for a lattice $L_\ell$ on which a multiple of the form
is perfect. The group $\Gamma_\ell$ normalises $H$. The lattices stable under $\Sp(L_\ell)$ are the multiples $\ell^kL_\ell$: if $L'$ is
stable, with $L'\subset L_\ell$ and $L'\not\subset\ell L_\ell$ after scaling, its image in $L_\ell/\ell L_\ell$
is a nonzero subspace stable under $\Sp_{10}(\FF_\ell)$, hence everything, and $L'=L_\ell$ by Nakayama's lemma.
So $\gamma L_\ell=\ell^{k(\gamma)}L_\ell$ for $\gamma\in\Gamma_\ell$, and the homomorphism $k$ from the compact
group $\Gamma_\ell$ to $\ZZ$ is trivial. Thus $L_\ell$ is stable under $\GQ$.
For any $x,y\in H$ there are elements of $\Gamma_\ell$ differing from them by
scalars. Their commutator equals $[x,y]$. Since $\Sp(L_\ell)$ reduces onto
$\Sp(L_\ell/\ell L_\ell)$ and this finite symplectic group is perfect for
$\ell\ge5$, the reduction of $\Gamma_\ell$ contains the entire symplectic group.
\end{proof}

\subsection{The product argument}\label{ss:proofD}
The two preceding results are combined with Goursat's lemma.

\begin{proof}[Proof of \cref{thm:D}]
Let $K$ be a finite Galois extension of $\QQ$ and $c$ a conjugacy class of $\Gal(K/\QQ)$. Let $S\subset\Sigma$ be
a finite set of primes $\ell\ge5$ with $\#\mathrm{PSp}_{10}(\FF_\ell)>[K:\QQ]$, and let
\[
 \bar\rho_S\colon\GQ\to\Gal(K/\QQ)\times\prod_{\ell\in S}\GSp(L_\ell/\ell L_\ell)
\]
be the product of the natural maps, with image $\mathcal G$.

\emph{Step 1: $\mathcal G\supset\{1\}\times\prod_{\ell\in S}\Sp_{10}(\FF_\ell)$.} Let $\mathcal G_K$ be the image
of $\Gal(\Qbar/K)$, a normal subgroup of $\mathcal G$ of index at most $[K:\QQ]$ contained in
$\{1\}\times\prod_\ell\GSp_{10}(\FF_\ell)$, and $\mathcal G_K'$ its commutator subgroup, contained in
$\prod_\ell\Sp_{10}(\FF_\ell)$. The projection of $\mathcal G$ to the factor $\ell$ contains
$\Sp_{10}(\FF_\ell)$ (\cref{prop:larsen}); the projection of $\mathcal G_K$ is a normal subgroup of index at most
$[K:\QQ]$ of it, and its intersection with the perfect group $\Sp_{10}(\FF_\ell)$ is a normal subgroup of index
less than $\#\mathrm{PSp}_{10}(\FF_\ell)$, hence equal to $\Sp_{10}(\FF_\ell)$, because a proper normal
subgroup of $\Sp_{10}(\FF_\ell)$ is central. So $\mathcal G_K'$ projects onto each
$\Sp_{10}(\FF_\ell)'=\Sp_{10}(\FF_\ell)$. The groups $\Sp_{10}(\FF_\ell)$, $\ell\in S$, are perfect and their
proper normal subgroups are central, so the only simple quotient of $\Sp_{10}(\FF_\ell)$ is
$\mathrm{PSp}_{10}(\FF_\ell)$, of order $\frac12\ell^{25}\prod_{i=1}^5(\ell^{2i}-1)$; these simple groups are
pairwise non-isomorphic for distinct $\ell$. By Goursat's lemma the image of $\mathcal G_K'$ in a product of two
factors, which projects onto both, is the inverse image of the graph of an isomorphism between a quotient of
one factor and a quotient of the other; a nontrivial common quotient would have a common simple quotient, so the two quotients
are trivial and the image is the product of the two factors. A subgroup of a product of finitely many perfect groups that projects onto the product of any two
factors is the whole product~\cite[Lemma~5.2.2]{Ribet}. Hence $\mathcal G_K'=\prod_{\ell\in S}\Sp_{10}(\FF_\ell)$.

\emph{Step 2: counting.} Let $\mathcal N=\{1\}\times\prod_{\ell\in S}\Sp_{10}(\FF_\ell)\subset\mathcal G$. For
$\gamma=(\kappa,(\gamma_\ell))\in\mathcal G$ the coset $\gamma\mathcal N$ is the product of the sets
$\gamma_\ell\Sp_{10}(\FF_\ell)$, which consist of all elements of a fixed multiplier. By \cref{lem:count} the
proportion of elements of $\gamma\mathcal N$ all of whose components have a reducible characteristic
polynomial is at most $(\frac{10}{11})^{\#S}$. The set $\mathcal C$ of elements of $\mathcal G$ with first
component in $c$ and with all characteristic polynomials reducible is stable under conjugation and is a union
of subsets of cosets of $\mathcal N$ contained in the inverse image $\mathcal G_c$ of $c$; hence
$\#\mathcal C\le(\frac{10}{11})^{\#S}\#\mathcal G_c$.

\emph{Step 3: Chebotarev.} If $P_p$ is reducible over $\QQ$, it is reducible modulo every prime $\ell$; and for
$p\notin S_0\cup S$ unramified in $K$ the reduction of $P_p$ modulo $\ell\in S$ is the characteristic polynomial
of the $\ell$-component of $\bar\rho_S(F_p)$. By Chebotarev's theorem the set of primes $p$ with Frobenius class
$c$ in $K$ and $P_p$ reducible has upper density at most $\#\mathcal C/\#\mathcal G$, that is, at most
$(\frac{10}{11})^{\#S}$ times the density $\#\mathcal G_c/\#\mathcal G$ of the primes with Frobenius class $c$.
Since $\Sigma$ is infinite, $\#S$ can be taken arbitrarily large.
\end{proof}

\section{Full Weyl group over every fixed number field}\label{sec:weyl}

Irreducibility can be strengthened without enlarging the set of auxiliary hypotheses.
Write $\mathcal W_g=(\ZZ/2\ZZ)^g\rtimes S_g$ for the permutation group of $g$ unordered
pairs, allowing independent exchanges within the pairs.

\begin{lemma}\label{lem:signedcount}
Fix $g\ge1$. Over $k=\FF_q$ of odd order and for every $\mu\in k^\times$, the proportion
in the multiplier-$\mu$ coset of $\GSp_{2g}(k)$ having separable characteristic polynomial
and any prescribed conjugacy class of $q$-power Frobenius in $\mathcal W_g$ on its roots
is at least $1/(2|\mathcal W_g|)$ for all sufficiently large $q$, uniformly in $\mu$.
The pairs here have the form $\{x,\mu/x\}$.
\end{lemma}
\begin{proof}
The permutation of the pairs has cycles of lengths $d_1,\ldots,d_s$ summing to $g$.
A cycle of length $d$ is positive if the $d$-th power fixes its individual roots,
and negative if it exchanges them. These signed lengths determine the class, since
one may label the two roots consistently along each cycle up to the final step.

For a positive cycle take $x\in k_d^\times$, where $k_d=\FF_{q^d}$.
Act on $k_d\oplus k_d$ by multiplication by $x$ and $\mu/x$ on the two factors,
with alternating form $\Tr_{k_d/k}(uv'-u'v)$ on $(u,v),(u',v')$.
For a negative cycle take $x\in k_{2d}^\times$ with $x^{q^d+1}=\mu$, acting by
multiplication on $k_{2d}$ with the alternating trace form of \cref{lem:count}
using $\sigma(t)=t^{q^d}$. Both blocks have multiplier $\mu$. The numbers of choices
are $n_d^+=q^d-1$ and $n_d^-=q^d+1$.

In either case the proposed roots are $x^{q^j},\mu/x^{q^j}$ for $0\le j<d$.
A collision within a block implies $x^{q^j}=x$ for some $0<j<d$ or
$x^{q^j+1}=\mu$ for some $0\le j<d$, by applying an inverse Frobenius.
These equations exclude $O_g(q^{d-1})$ choices. A collision with earlier
blocks excludes at most $2g$ further choices since their roots are stable under
Frobenius and $x\mapsto\mu/x$. Taking the orthogonal sum therefore gives at least
$(1-O_g(q^{-1}))\prod_i n_{d_i}^{\pm}$ ordered choices with all roots distinct.
One polynomial accounts for at most $2^g g!$ choices, by labelling the pairs
and choosing a first root in each.

For distinct roots every commuting operator preserves the blocks.
On a positive block the two irreducible factors are different and the symplectic
centraliser consists of the multiplications $(y,y^{-1})$, $y\in k_d^\times$.
On a negative block it is the norm-one subgroup of $k_{2d}^\times$, as in
\cref{lem:count}. The full centraliser in $\Sp_{2g}(k)$ therefore has size
$\prod_i n_{d_i}^{\pm}$. Taking one $\Sp_{2g}(k)$-class per polynomial proves
the claimed lower bound.
\end{proof}

\begin{theorem}\label{thm:weyl}
Fix a number field $L$, a Galois number field $K$ and a conjugacy class $c$ of
$\Gal(K/\QQ)$. For a set of relative natural density one among primes $p$ of class
$c$, the following hold simultaneously.
\begin{enumerate}
\item The splitting field of $P_p$ over $L$ has group $\mathcal W_5$ on the roots.
In particular the splitting field of $R_p$ over $L$ has group $S_5$.
\item Choosing one $\alpha_i$ from each pair $\{\alpha_i,p^3/\alpha_i\}$,
the six numbers $p,\alpha_1,\ldots,\alpha_5$ are multiplicatively independent.
\item For every $r\ge1$ the characteristic polynomial of $F_p^r$ on $W_\ell$,
$\ell\ne p$, is irreducible over $L$ and has the same splitting field over $L$
as $P_p$.
\end{enumerate}
\end{theorem}
\begin{proof}
Replace $L$ by its Galois closure. The set $\Sigma$ constructed in the proof of
\cref{prop:larsen} has Dirichlet density one, so infinitely many of its members
split completely in $L$ by Chebotarev. Use only those auxiliary primes, large
enough for \cref{lem:signedcount} and the group-order bound in the proof of
\cref{thm:D}. Fix a conjugacy class $C$ in $\mathcal W_5$. For any finite set
$S$ of these primes, the same product argument as in \cref{thm:D} bounds the
relative upper density of primes for which no reduction at $\ell\in S$ is separable
of class $C$ by
\[
 \left(1-\frac{1}{2|\mathcal W_5|}\right)^{|S|}.
\]
If such a reduction occurs, with $\ell\ne p$, the distinct roots lift bijectively
to the roots in an unramified extension of $\Ql$. A prime of $L$ above $\ell$
has residue field $\Fl$, so arithmetic Frobenius there induces exactly that class
in the splitting field over $L$. The reduction bijection respects $x\mapsto p^3/x$.
Thus the subgroup of $\mathcal W_5$ over $L$ meets $C$. Letting $|S|$ tend to
infinity and taking all finitely many classes shows that this subgroup meets
every class for relative density one. A proper subgroup of a finite group misses
a conjugacy class, since the transitive action on its cosets has average fixed point
count one and the identity fixes more than one point. This proves (1), including
the assertion on $R_p$ by taking the induced action on the pairs.

If $p^a\prod_i\alpha_i^{b_i}=1$, exchanging only the two roots in pair $i$
shows that $(\alpha_i^2/p^3)^{b_i}=1$. If one $b_i$ is nonzero, transitivity
forces every root to be $p^{3/2}$ times a root of unity. The splitting field over
$\QQ$ would lie in the compositum of a cyclotomic field and $\QQ(\sqrt p)$,
an abelian extension, contradicting (1). Thus all $b_i$ and then $a$ are zero.
This proves (2). Consequently no quotient of distinct roots is torsion. The
$r$-th power map is a Galois-equivariant bijection of the two root sets for
every $r\ge1$, proving (3).
\end{proof}

The quantifier on $L$ is essential. The exceptional set of primes may depend on $L$,
and taking a completion at a varying coefficient prime is outside the statement.
In particular \cref{thm:weyl} does not rule out a local quadratic divisor of every
$R_p$ at one fixed $\ell$.

\section{The middle lattice and algebraic classes on the boundary}
\label{sec:lattice}
For $V=W,U$ let $2^{k_i^V}$ be the elementary divisors of the form on
$M_V\otimes\ZZ_2$, listing just one divisor for each alternating block
in divisibility order. Write $k^U=k_1^U$.
\subsection{Computing the two elementary divisor lists}\label{ss:boundary}
We now use the actual cover, beyond the two abstract rational blocks.
Let $C_i$ be the smooth completion of $y_i^2=f_i(z_i)$, a projective line, and
$C_i^\circ$ its complement of the four points over zero and infinity. The argument
works for all nondegenerate reciprocal four-row covers with the staircase resolution
of \cref{ss:setting} and $\prod\gamma_i=1$. Nondegeneracy means distinct nonzero
slopes in each row and no transversal product equal to one.

\begin{theorem}\label{thm:boundary}
The integral homology of $Y(\CC)$ is torsion free.
Its Betti numbers are $(1,0,37,12,37,0,1)$. On middle cohomology $e_\chi$ is the identity and the
plus and minus ranks for $J$ are two and ten. For the unimodular middle
$\ZZ_2$-lattice $H$ we have
\[
 (k^W_1,k^W_2,k^W_3,k^W_4,k^W_5)=(0,0,0,0,1),\quad k^U=1,\quad
 H/(M_W\oplus M_U)\simeq(\ZZ/2)^2 .
\]
\end{theorem}
\begin{proof}
\emph{The open fibre.} Put $B=\prod_i C_i^\circ$, $f=\prod_i z_i:B\to\CC^\times$
and $Y^\circ=f^{-1}(1)$. In degrees $j\le2$ the inclusion of $Y^\circ$ in the
pullback $\widetilde B$ of the universal cover of $\CC^\times$ induces an
isomorphism on integral homology. We justify this for the nonproper map $f$.

Compactify the graph over $t\in\CC^\times$ by resolving $\prod z_i=t$ torically
(scale one coordinate by $t$), then pulling back the four double covers. This is
proper over the base. At the boundary the vanishing and polar coordinates are
unbranched. The remaining finite nonzero coordinates are independent torus
coordinates on the stratum, possibly with an extra torus coordinate over a
two-zero, two-pole point. Indeed their characters form a primitive direct summand
in the character lattice of the orbit, as one can omit a boundary index in the
relation $\prod z_i=t$. In a smooth fan chart the boundary equations are coordinate
hyperplanes. The free coordinates are units with independent differentials along
the orbit, and together with $t$ can be included among the local coordinates.
At each branch replace the corresponding free local parameter by its square root.
Thus the boundary is relatively normal crossing. In the interior the only critical
points occur when all four rows ramify. There are sixteen, all nondegenerate since
$\log f$ is a sum of one-variable functions with simple critical points. None lies
over $1$.

On the universal cover write $t=\exp w$ and exhaust by closed discs centred at
zero with regular radii. On each compactified inverse image $|w|^2$ has, away from
its minimum fibre, only the interior critical points described above. The real
quadratic term there is the real part of a nondegenerate complex quadratic form,
of real index four. Near the boundary lift the radial field in the relative
coordinates above, tangent to every boundary face. Patch the lifts by a partition
of unity with a gradient-like field in the interior. The Morse deformations
preserve the complement, since the flows exist on compact strips and preserve
each face in both directions. A small disc retracts to the minimum fibre by
the same lifting argument. At a critical radius one attaches disjoint real
four-handles in the interior, even for coincident critical values. Passing to
the union proves the assertion. Compare \cite[Section~5]{DPScover}.

Each punctured line retracts to a bouquet of three circles. Choose a free basis
mapping by $z_i$ to $1,0,0$ in $\ZZ$, multiplying the other generators by powers
of a meridian over zero. Over $A=\ZZ[t,t^{-1}]$ the cellular complex of
$\widetilde B$ is the tensor product of four two-term complexes $A^3\to A$ with
row $(t-1,0,0)$. Selecting a zero edge in each of $k$ rows gives a shifted Koszul
complex on $4-k$ copies of $t-1$. Subtracting the first generator from the others
leaves one nonzero differential. For $j\le2$ the homology over all choices is free
over $\ZZ$ of rank
$\sum_{k=0}^j \binom4k 2^k \binom{3-k}{j-k}$.
It injects into $H_j(B,\ZZ)$ by $t=1$, since the surviving wedges specialise to part
of an integral basis. The ranks in degrees one and two are $11$ and $43$.

\emph{Filling the boundary.}
Write $V_i=\ZZ^4/\langle(1,1,1,1)\rangle$ with meridians $e_{ia}$ labelled
$a=0,1$ over zero and $a=2,3$ over infinity. Put $V=\bigoplus V_i$.
The image of $H_1(Y^\circ,\ZZ)$ is the kernel in $V$ of the map taking the
first two meridians in each row to $1$ and the other two to $-1$, by the
description of the cyclic cover. The group $H_2(Y^\circ,\ZZ)$ embeds in
$\bigoplus_{i<j}V_i\otimes V_j$. The rays of the small resolution give $48$
boundary components indexed by edges $e=((i,a),(j,b))$ with $i\ne j$,
$a<2\le b$. Each open stratum has the other two rows free, so it is connected.
Its meridian maps to $m_e=e_{ia}+e_{jb}$ since both local orders are one.
Two edges with one shared labelled endpoint and three distinct row indices meet
along a curve. The local linking torus maps to the projection of $m_e\wedge m_{e'}$
onto the distinct-row summands by the cross product on the product of bouquets.
It bounds in $Y$ by filling one meridian disc.

Here are the finite integer calculations used below. A unit entry means an invariant
factor equal to one. The complete matrices are generated by \file{boundary.py}.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Rows of the matrix & size & rank & unit entries\\
\midrule
$m_e$ & $48\times12$ & 11 & 11\\
Projected wedges for the indicated pairs & $192\times54$ & 43 & 43\\
Signed squares on four distinct rows & $96\times48$ & 33 & 33\\
\bottomrule
\end{tabular}
\end{center}
Explicitly replace $e_{i3}$ by $-e_{i0}-e_{i1}-e_{i2}$. In the second matrix
use all two by two minors of the two rows with columns in distinct blocks. In the
last use the alternating coefficients $1,-1,-1,1$ on a rectangle of two zeros
and two poles on four different rows with either label at every vertex.
Integral Smith reduction gives the displayed numbers. The first two spans
are primitive of full required rank in their ambient free groups, hence
generate the two open homology groups.

By excision and Thom isomorphism, $H_j(Y,Y^\circ;\ZZ)=0$ for $j<2$ and
$H_2(Y,Y^\circ;\ZZ)=\ZZ^{48}$. Intersections of boundary components have real
codimension at least four, so chains through dimension three can avoid them
by transversality. The boundary map sends a normal disc to its meridian.
The linking tori kill the image of $H_2(Y^\circ,\ZZ)$. Thus
\[
 H_1(Y,\ZZ)=0,\qquad H_2(Y,\ZZ)=\ker(\ZZ^{48}\longrightarrow V),\quad e\mapsto m_e .
\]
The coordinates of a curve in the last description are intersections with the
boundary divisors. Duality and the universal coefficient theorem give torsion
freeness in all degrees.

\emph{Ranks and the involution.}
The open Euler characteristic is $-64$. Expand the product of the four counts
$2-\mathbf1_{\rm branch}$ on the torus by Euler integration. Fewer than three
fixed branch coordinates leave a positive-dimensional torus, exactly three give
$-4\cdot2^3\cdot2$, and four do not occur. For unordered types of the numbers
of zero and polar coordinates $(1,1),(2,1),(3,1),(2,2)$ the boundary contributions,
including both orders, are $192,-384,128,192$ respectively. Each fixed position
has two labels, each free punctured line has Euler characteristic $-2$, and each
two-by-two node is replaced by a line. Thus $\chi(Y)=64$ and $b_3=12$.
The quotient by any one deck involution has no odd rational cohomology.
Over each toric orbit the free coordinates split off as torus factors as above.
Pulling back the other three covers replaces some factors by punctured lines and
some boundary labels by finite sets. These pieces have compactly supported
cohomology of diagonal Hodge type. The filtration by orbits gives this property
for the quotient. Its cohomology is pure, being the invariant part of the
smooth projective cover with rational coefficients. Thus odd degrees vanish
and every deck involution acts by $-1$ on $H^3$.

Choose the pole labels so that $J$ exchanges $a$ and $a+2$ for $a<2$.
It reverses every edge, exchanging the two types of labels. On $V$ its trace is
$-4$, and on the cyclic quotient of $V$ it acts by $-1$. Its trace on $H^2(Y,\QQ)$
is therefore $0-(-4+1)=3$. Fixed points must lie in the torus. There
$z_i=\pm1/\gamma_i$ and neither value is a branch point. The condition on $y_i$
forces the plus sign in every row. The sixteen independent choices of the four
$y_i$ give isolated fixed points with derivative $-1$ on the tangent space.
Lefschetz gives $\Tr(J\mid H^3)=2+2\cdot3-16=-8$.

\emph{Integral gluing.}
Use $\FF_2$ coefficients and put $s=\operatorname{rank}(1+J\mid H^3)$.
Then $s\le2$ from the rational rank. By the dual presentation, $H^2$ is the
edge space modulo the column span of the meridian matrix $M$. If $P$ is the
edge permutation above, binary elimination gives
$\operatorname{rank}[M\mid I+P]-\operatorname{rank}M=27-11=16$.
Consider the Borel cohomology spectral sequence for $\langle J\rangle$, inverting
the degree-one generator $u$ of $H^*(B\langle J\rangle,\FF_2)$ and extending
scalars to $\FF_2(u)$. Equivalently work in sufficiently high total degree, since
there are only seven rows. The periodic resolution gives
$\ker(1+J)/\operatorname{im}(1+J)$ in each stable row. By duality the dimensions
from row zero to row six are
\[
                 1,\quad0,\quad5,\quad12-2s,\quad5,\quad0,\quad1 .
\]
The limiting dimension is sixteen. Indeed remove small invariant balls around
the fixed points. The complement and boundary spheres are free, so their
equivariant cohomology is that of finite-dimensional quotients. After inverting
$u$ in Mayer--Vietoris only the fixed-point contributions survive.

Row zero survives by a fixed section, and row six by the equivariant Gysin class
of a fixed point, restricting on the fibre to a point class. At least four
dimensions survive in row two. On each $C_i\simeq\PP^1$ the involution is diagonal
in suitable coordinates with eigenvalues $1,-1$. Pull back a linearised
$\mathcal O(1)$ from each row. Its equivariant first Chern class restricts at
the fixed points to $u^2$ times the corresponding Boolean coordinate, since the
complex sign line has mod-two first Chern class $u^2$. These four functions are
independent modulo constants on the full Boolean cube. After multiplication by
any sufficiently high power of $u$, a relation dropping into rows below two would
be impossible, as only the constant row survives there.

The only differentials left are $d_2$ from row four to three and from three to
two, and $d_3$ from four to two. The two $d_2$ maps have equal rank by the product
rule on rows four and three, whose product vanishes in degree seven. Indeed the
pairings of complementary stable rows are perfect since $1+J$ is self-adjoint
and its image is the annihilator of its kernel. Total incoming rank at row two
is at most one. Hence all differentials together have rank at most two, whence
$16\ge24-2s-4$. Thus $s=2$.

Finally the two intersections are primitive in $H$ and are each other's
orthogonal complements. Projection onto $U$ maps $H$ onto $M_U^\vee$ by
extension of linear forms from a primitive summand. Therefore
$(1+J)H=2M_U^\vee\subset M_U$. Its reduction has dimension two and
$M_U/2M_U$ injects into $H/2H$. Nakayama gives equality with $M_U$, so $k^U=1$.
Projection onto either summand identifies $H/(M_W\oplus M_U)$ with its discriminant
group. This proves the list for $W$. At odd primes the two
eigenspaces are integrally orthogonal direct summands by the projectors
$(1\pm J)/2$, hence both are unimodular there.
\end{proof}

\begin{corollary}[Cycles over a multiquadratic field]\label{cor:descent-eight}
For rational rows as above and $K=\QQ(\gamma_1,\gamma_2,\gamma_3)$
the even cohomology has integral bases represented by cycles over $K$,
and the pure middle tensors $P_H$ and $2P_U$ are classes of cycles
over $K$ with integral coefficients, after the appropriate twists.
\end{corollary}
\begin{proof}
The boundary divisors, defined over $K$, span integral $H^2$ by the dual
meridian presentation. We verify the corresponding assertion for curves.
For a vector in the kernel of the meridian map the sums of its edge coefficients
at the four vertices in row $i$ all equal an integer $c_i$, by the defining
relation of $V_i$. For a curve this is its degree under projection to $C_i$,
since the pullback of a puncture is the sum of the incident divisors with
multiplicity one. To realise the $i$-th coordinate vector fix a zero and a pole
in two other rows and a nonpunctured $K$-point in the fourth. Vary the $i$-th
point freely. There is no two-by-two node on this curve. Each $C_j$ is rational
over $K$ since it has a point over zero.

The subgroup with all $c_i=0$ has rank $37-4=33$. Above a two-by-two node
the exceptional line has intersection vector the corresponding signed square
up to overall sign. Indeed the local equation is $xy=uv$ after multiplying a
coordinate by a unit. In the small resolution the four toric rays satisfy the
rectangle relation with coefficients $1,-1,-1,1$. The two divisors off the
chosen diagonal each meet the line transversely at one end, and the other two
degrees follow from the principal coordinate divisors. The row covers are
unramified at the node. All $96$ lines are defined over $K$ and the third
Smith calculation proves that their span is primitive of rank $33$. They
therefore generate this subgroup integrally.

Choose integral dual bases of divisors and curves over $K$. Subtract from the
diagonal the exterior products for these bases in both orders and the two end
terms from a $K$-point (for example a rational point on a split exceptional line). What remains represents the pure middle projector,
equivalently the tensor $P_H=P_W+P_U$ up to sign. Composing with $1+J$ gives
$2P_U$. Both are integral algebraic classes over $K$.

\end{proof}
\subsection{Pairing tensors}
\begin{proposition}[Symplectic first fundamental theorem]\label{prop:lat-fft}
Over an infinite field $k$ let $V$ be a finite-dimensional space with
a nondegenerate alternating form. The invariants in $V^{\otimes 2r}$
are spanned by all placements of $r$ copies of $P_V$ on disjoint
pairs of positions. In characteristic zero the odd invariant spaces vanish.
\end{proposition}
\begin{proof}
Identify the last $r$ factors with duals by the form. The result of
Dipper, Doty and Hu \cite[Theorem~1.4]{DipperDotyHu} says that the
commuting endomorphisms of $V^{\otimes r}$ are the image of the Brauer
algebra over an arbitrary infinite field. Each basis diagram is a
matching on $2r$ vertices. Under the identification an edge between
the two rows is an identity, and an edge inside a row is an evaluation
or a coevaluation. Raising all the indices by the form turns each
into the inverse pairing, up to sign. The odd assertion follows
by applying $-1\in\Sp(V)$.
\end{proof}

\section{Certificates for simultaneous Frobenius fields}\label{sec:digits}
We give a finite-matrix procedure for reproducing the quintics
through $997$. We use the trace method of Dwork in the form of
Harvey \cite[Theorem~3.1]{digitHarvey} and its polytope variant
\cite[\S2]{digitKyng}. We work at $p\ge17$ here. For $p=11,13$
use the unscaled sums of \cref{ss:data}. Write $[y]$ for the
Teichm\"uller representative of $y$ and extend positive character
powers by zero.
\subsection{A polynomial approximation on the torus}
Let $M$ be a lattice of rank $n$, let $f\in\ZZ_p[M]$ have support in a full-dimensional
lattice polytope $\Delta$, and fix $1\le m\le p-1$. Write
$\theta=m/(p-1)$, $q=p^r$ and $\xi_q(y)=[y]^{(q-1)\theta}$, including zero.
This is a character with values in $\ZZ_p$ on nonzero elements. For a nonempty
face $\tau$ of $\Delta$ define
\[
 E_r(\tau)=\frac{1}{(q-1)^n}
 \sum_{x\in\operatorname{Hom}(M,\FF_q^\times)}\xi_q(\bar f_\tau(x)),\qquad
 E_r=\sum_{\varnothing\ne\tau\le\Delta}(-1)^{n-\dim\tau}E_r(\tau).
\]
The normalising denominator is retained
to all precisions. For $0\le h<m$ put $f_p=f(x^p)$ and
\[
 \Psi_h=f^{m-h}\sum_{j=0}^h\binom{-\theta}{j}(f^p-f_p)^j f_p^{h-j}.
\]
Its support lies in $(p-1)(h+\theta)\Delta$. The binomial coefficients
are $p$-integral by polynomial continuity from nonnegative integers.
Let $V_h$ be the free $\ZZ_p$-module of polynomials supported on the lattice
points in the interior of $(h+\theta)\Delta$. Put $g=\operatorname{rank} V_0$.
Define $A_h(v)=\mathcal C_p(\Psi_h v)$, where $\mathcal C_p$ keeps
the exponents in $pM$ and divides those exponents by $p$. The support bound
and convexity show $A_h(V_h)\subseteq V_h$.

\begin{lemma}[Interior trace]\label{lem:r4int}
For every $r\ge1$ one has
\[
 \operatorname{tr}(A_h^r)\equiv E_r\pmod{p^{h+1}} .
\]
\end{lemma}
\begin{proof}
First use all lattice points of $(h+\theta)\Delta$. The matrix entries
are $[x^{pu-v}]\Psi_h$. If the output $u$ is on a face, equality in
the exposing inequality forces the input to be on that face and the
coefficient to come from the same exposed part. Thus for every face
we can use its closed point set, replacing $f$ by $f_\tau$ in the formula.
Here and below a face means a face of the specified support polytope,
even if all its coefficients reduce to zero.

For a closed face the trace of the $r$-th power sums the coefficients at
exponents $(q-1)u$ of $\prod_{i=0}^{r-1}\Psi_{h,\tau}(x^{p^i})$.
Indeed the coefficient condition on the first exponent gives the required
divisibility by $p$ for the first transition. The remaining equations
follow by dividing by $p$ and repeating. Each intermediate point stays
on the scaled face by convexity, and the final point is $u$. Conversely
a closed path gives just this telescoping exponent. All exponents in
$(q-1)M$ in the product are included by the support bound. By character
orthogonality the sum is the average value over Teichm\"uller points.

Evaluate there and write $y_i=f_\tau(x^{p^i})$ with cyclic indices.
If the reduction vanishes, all $y_i$ vanish modulo $p$ and each summand
in a factor is divisible by $p^{(m-h)+j+h-j}=p^m$. Otherwise all are units.
As $y_i^p/y_{i+1}\in1+p\mathcal O$, the binomial expansion gives
\[
 \prod_i\Psi_{h,\tau}(x^{p^i})\equiv
 \prod_i y_i^{m-h} y_{i+1}^{h}
       (y_i^p/y_{i+1})^{-\theta}
 =Y^m(Y^{p-1})^{-\theta}\pmod{p^{h+1}},
 \quad Y=\prod_i y_i\in\ZZ_p^\times.
\]
The powers on principal units are continuous binomial powers, so this
last expression is the $m$-th power of the Teichm\"uller part of $Y$.
The reduction of $Y$ is the norm of $\bar f_\tau(\bar x)$, giving precisely
$\xi_q(\bar f_\tau(\bar x))$. Finally a closed path meeting a proper face
stays in that face by the exposing inequality. Alternating over faces
keeps just the interior paths by the Euler relation for faces. This proves
the congruence.
\end{proof}

\subsection{Lowering the level for exterior coefficients}
Set $\mathcal E(T)=\exp(-\sum_{r\ge1}E_rT^r/r)$ and $g_j=\operatorname{rank}V_j$.
For $0\le s\le h<m$ and $k\ge0$ put
\[
 w_s(k)=\sum_{j=0}^{s-1}\max(0,k-g_j).
\]
This notation measures simultaneous restrictions on the possible image dimensions.

\begin{theorem}[Lowering the level]\label{thm:lower}
For $1\le k<p$ and $0\le s\le h<m$ one has
\[
 [T^k]\mathcal E(T)\equiv [T^k]\det(1-TA_s)
 \pmod {p^{\min(h+1,\,s+1+w_s(k-1))}} .
\]
Moreover $[T^k]\det(1-TA_h)$ has valuation at least $w_h(k)$.
\end{theorem}
\begin{proof}
Newton's recursion and \cref{lem:r4int} identify the left side with the
level-$h$ determinant coefficient modulo $p^{h+1}$, as $1,\ldots,k$ are units.
If $f=0$ both determinants are one, so suppose $f\ne0$. Write $A_h$ as
a sum of operators $D_j$ indexed by the terms of $\Psi_h$. Then
\[
 D_j(V_h)\subseteq p^j f^{h-j} V_j .
\]
Indeed pull $f_p^{h-j}$ out of the Cartier operator as $f^{h-j}$.
The remaining exponent bound before division by $p$ is
$m-h+pj+h+\theta=p(j+\theta)$ with interior input, and the difference
$f^p-f_p$ is divisible by $p$. The spaces $f^{h-j}V_j$ are nested by
convexity. In a nonzero term of a $k$-rowed minor expanded by columns,
at most $g_j$ columns can have indices at most $j$. Thus at least
$\max(0,k-g_j)$ indices exceed $j$. Summing gives the claimed valuation.

If a term uses an index above $s$, its corresponding column costs at least
$s+1$ and the other columns cost at least $w_s(k-1)$. We can drop all
such terms at the indicated precision. The remaining operator maps into
$f^{h-s}V_s$. On an element $f^{h-s}v$ its value is $f^{h-s}A_s(v)$
by cancellation of exponents in the defining sum. Multiplication by
$f^{h-s}$ is injective. Over the fraction field the induced map on the
quotient is zero, so the determinant of one minus the truncated operator
times $T$ equals $\det(1-TA_s)$, also over the integer ring.
\end{proof}
In particular when $g=1$, level one suffices for coefficient $k$ modulo
$p^k$ as soon as $2\le k\le m$. One can take $h=k-1$ in the proof.
The restriction on $k$ avoids division by a nonunit in Newton's recursion.

\subsection{Faces of the projected cube}
We now apply the result with $\Delta$ the image of $[0,2]^4$ in
$M_\RR=\RR^4/\RR(1,1,1,1)$, $\theta=1/2$ and $f=\prod_i f_i(z_i)$
on the torus $\prod z_i=1$. A lattice class lies in the interior of
$(h+1/2)\Delta$ exactly when its coordinate range is less than $2h+1$.
Indeed a diagonal translation must put all entries strictly between zero
and $2h+1$. The closed polytope is given by the corresponding weak
inequalities on pairwise differences. Thus $g_0=1$ and $g_1=3^4-2^4=65$.

For the rest of the calculation write $w_r=\Tr(F_p^r\mid W_\ell)$
and $u_r=q a_q(E)$. We no longer use $w_s(k)$ for the level weights.
With the $e_j$ of \cref{ss:data} we claim
\begin{equation}\label{eq:interiorfour}
 E_r=\frac{w_r+u_r+q^3(e_1+e_3)+(q^2+q^3)e_2}{(1-q)^3}.
\end{equation}
The full face gives $T_q/(q-1)^3$. A nonzero exposing vector has sum zero.
Its positive set $I$ and negative set $J$ are both nonempty, and its zero
set $S$ labels the free rows. Every such ordered partition occurs once
as a face, of dimension $|S|$. Indeed the free coordinate directions
are independent in the quotient, and the normal cone is determined by
the strict signs on the remaining rows. The fixed upper endpoints contribute
$\prod_{i\in I}\varepsilon_i$ since the monomials are squares. Each free row
contributes $(-1-\varepsilon_i)/(q-1)$ since a separable quadratic of leading
coefficient $A_i$ has character sum $-\eta_q(A_i)$ on the full line
and $f_i(0)=1$. The full-line identity follows by completing the square
and counting the $q-1$ solutions of $(x-y)(x+y)=c$ for $c\ne0$. The free variables can be chosen independently.

After the alternating sign, each proper face contributes
$-\prod_{i\in I}\varepsilon_i\prod_{i\in S}(1+\varepsilon_i)/(q-1)^{|S|}$.
For a given monomial on $j$ labels its coefficient is the negative of
\[
 \sum_{i=1}^j\sum_{l=1}^{4-j}\binom ji\binom{4-j}l(q-1)^{i+l-4}
 =\frac{(q^j-1)(q^{4-j}-1)}{(q-1)^4}.
\]
Insert $-T_q=w_r+u_r+e_1+(q+1)e_2+e_3$ from \eqref{eq:traces}.
After multiplication by $(1-q)^3$ the coefficients left on $e_1,e_3$
are $1-(1-q^3)=q^3$, and the one on $e_2$ is
$1+q-(1-q)(1+q)^2=q^2+q^3$. This proves \eqref{eq:interiorfour}.

\subsection{A finite recovery algorithm}
\begin{theorem}[Exact recovery at fixed level]\label{thm:fourlevels}
For every good $p\ge17$ of \eqref{eq:lift}, the five
coefficients of positive degree through degree five in
\[
                    p\det(1-(Z/p)A_4)\pmod {p^4}
\]
together with $u_1$ and the four quadratic signs at $p$ determine
$P_p$ exactly over $\ZZ$. The required matrix blocks, before removal
of a factor $p$ on the positive levels, can all be evaluated modulo
$p^5$. Their sizes are independent of $p$. No ordinarity is required.
\end{theorem}

\begin{proof}
\emph{Step 1. Precision after scaling.}
Write $D_k=[T^k]\mathcal E(T)$. For $1\le k\le5$ we have
\begin{equation}\label{eq:fourprec}
 D_k\equiv [T^k]\det(1-TA_4)\pmod {p^{k+3}}.
\end{equation}
Indeed $h=7<m$ and $s=4$ in \cref{thm:lower} give
$\min(8,5+\max(0,k-2))\ge k+3$. The dimensions
$g_i=(2i+1)^4-(2i)^4$ follow by taking representatives with
minimum coordinate zero. The determinant coefficient has valuation
at least $k-1$, so scaling by $p^{1-k}$ is integral.
\emph{Step 2. Exact power sums.}
Let $w_k$ be the trace of the $k$-th power on the rank-ten factor.
Given $w_j$ for $1\le j<k$, compute $E_j$ exactly by
\eqref{eq:interiorfour}, with the quadratic signs raised to the
$j$-th power. The complementary traces satisfy
$u_j=u_1u_{j-1}-p^3u_{j-2}$ with $u_0=2$. Compute the earlier $D_j$
again at the new precision by the logarithmic derivative identity
\[
       D_0=1,\qquad jD_j=-\sum_{i=1}^j E_i D_{j-i}.
\]
Every denominator here is a unit at $p$. Now \eqref{eq:fourprec}
and this same identity at $j=k$ determine $E_k$ modulo $p^{k+3}$
using the term $D_0=1$. Solve \eqref{eq:interiorfour} for $w_k$
at that precision. The earlier integral coefficients $c_j$ of
$P_p$ are known from the earlier power sums. The equation
\[
              k c_k=-w_k-\sum_{i=1}^{k-1}c_{k-i}w_i
\]
determines $w_k$ modulo $k$ as well. The two congruences combine
to one modulo $k p^{k+3}$ since $p>k$.

By \ref{P1} the interval for $w_k$ has endpoints
$\pm10p^{3k/2}$. Its length is smaller than $kp^{k+3}$ whenever
$20<kp^{3-k/2}$, which holds for $k\le4$ and $p\ge11$, and for
$k=5$ and $p\ge17$.
Existence of the required integer follows from the geometric trace,
and uniqueness from the interval length. Induction recovers all
$c_k$ through $k=5$. Finally $c_{5+j}=p^{3j}c_{5-j}$ for $1\le j\le5$
by the symplectic similitude pairing.

\emph{Step 3. Rectangular blocks.}
On the direct sum of $V_i$ for $0\le i\le4$ define
$U_i:V_i\to V_4$ by multiplication by $f^{4-i}$. In the opposite
direction use $L_i:V_4\to V_i$ given by
\[
       L_i(v)=\binom{-1/2}{i}\mathcal C_p
                  \bigl(v f^{m-4}(f^p-f_p)^i\bigr).
\]
The ranges follow from the support calculation of the proof of \cref{thm:lower}.
With $U$ the block row and $L$ the block column we have $A_4=UL$.
The determinant of $1-TUL$ equals
that of $1-TLU$ by eliminating either identity block in the matrix
with diagonal identity blocks and off-diagonal blocks $TU,L$.
Writing $M_{ij}=L_iU_j$, let $H_{rj}:V_j\to V_r$ have entries
\[
               H_{rj}(u,v)=[z^{pu-v}]f^{m-j+pr}
\]
in the monomial bases. The binomial theorem and extraction of powers
of $f_p$ give
\[
 M_{ij}=\binom{-1/2}{i}
 \sum_{r=0}^i(-1)^{i-r}\binom ir
               \operatorname{mult}(f^{i-r})H_{rj}.
\]
The original formula for $L_i$ shows divisibility by $p^i$.
Separate the single level-zero coordinate and write
\[
      LU=\begin{pmatrix}a_0&r_0\\p b_0&p C_0\end{pmatrix}.
\]
All four blocks are integral. Schur complementation gives
\begin{equation}\label{eq:fourblocks}
 p\det(1-(Z/p)A_4)=\det(1-ZC_0)
    \bigl(p-a_0Z-Z^2r_0(1-ZC_0)^{-1}b_0\bigr).
\end{equation}
This also proves integrality in every degree on the left. In the
positive block row $i$ the entries of $b_0,C_0$ are divisible by
$p^{i-1}$. Compute $M_{ij}$ modulo $p^5$ before dividing once by $p$,
obtaining at least four digits in every block.

\emph{Step 4. Removing the largest blocks.}
Through degree five the determinant on the right is determined by
$\Tr(C_0^k)$ for $1\le k\le5$ by Newton's identities, and the last
term requires $r_0C_0^v b_0$ for $0\le v\le3$. For every trace
of length at least two and every such path, an occurrence of block
$(i,j)$ of $C_0$ costs at least $(i-1)+(j-1)$ powers of $p$.
Even if $i=j$, the two visits occur at distinct positions of the
product. Hence all blocks with $i+j>5$ may be omitted in these
products. A length-one trace requires separate treatment. By cyclicity
of rectangular traces,
\[
 \Tr(M_{ii})=\binom{-1/2}{i}
     \sum_{r=0}^i(-1)^{i-r}\binom ir
                 \sum_{u\ \text{in level }r}[z^{(p-1)u}]f^{m-r+pr}.
\]
Indeed moving multiplication by $f^{i-r}$ to the input of $H_{ri}$
changes its exponent $m-i+pr$ to $m-r+pr$. Thus the diagonal data
suffice for $\Tr(C_0)=p^{-1}\sum_{i=1}^4\Tr(M_{ii})$.
The remaining entries of $H_{rj}$ are sums along one diagonal of
products of four univariate coefficients. Given a representative of
$pu-v$, sum over all translates by the diagonal vector whose four
coordinates lie in $[0,2(m-j+pr)]$, multiplying the four row
coefficients at each translate.
\end{proof}

\subsection{Disjoint fields on the finite list}\label{ss:signed156}
Let
$\mathcal T=\{19,29,31,41,61,67,331\}$ and let $\mathcal S$ be
the set of primes from $13$ to $997$ outside $\mathcal T$.
Write $B_5=(\ZZ/2)^5\rtimes S_5$ for the permutation group of five
unordered pairs, allowing independent flips.

\begin{theorem}\label{thm:signed156}
The compositum of the splitting fields of $P_q$ for
$q\in\mathcal S$ and of $R_q$ for $q\in\mathcal T$ has group
\[
                         B_5^{156}\times S_4^7 .
\]
For each of the latter seven quintics there is a single rational
linear factor.
\end{theorem}
\begin{proof}
We give the certificate in detail so the finite computation can be
repeated without computing a number field of large degree.

\emph{Input.} Use \cref{ss:data} at $13$ and \cref{thm:fourlevels} from $17$ through
$997$. In \file{code/fields}, \file{dual.txt} records the five scaled
coefficients at each prime, and \file{dual.json} records the reconstructed
polynomials in descending degree. The check of the paired form is the
polynomial identity
\[
          P_q(X)=X^5 R_q(X+q^3/X).
\]
The coefficient of $X^9$ is a $q$-adic unit in each of the 156 cases.
The coefficient of $X^{10-j}$ is divisible by $q^{j-1}$ for
$1\le j\le10$. Thus one slope is zero and the others are at least one.

\emph{Local certificates.} Each entry in the first three witness
columns of \file{witnesses.csv} for $q\in\mathcal S$ is an odd prime.
Factor modulo these primes, rejecting nonsquarefree reductions in
each test. The first gives a five-cycle on $R_q$, the second gives
a transposition or type $(2,3)$. Cubing in the latter case gives a
transposition. Its conjugates by a five-cycle generate $S_5$, since
the corresponding graph is connected. At the third prime the types
on $(R_q,P_q)$ are either
\[
           ((1,1,3),(1,1,2,3,3))\quad\text{or}\quad
           ((1^5),(1^8,2)).
\]
Cubing gives an element in the kernel moving just two roots.
Conjugacy gives all five flips. For $q\in\mathcal T$ divide out the
root in \file{quartic.csv}. Types $(4)$ and $(3,1)$ on the quartic
give $S_4$, since the order is divisible by twelve and the group
contains an odd permutation.

\emph{Joint certificate.} Take both discriminants in each signed
case and the quartic discriminant in each remaining case. For the first
351 primes $r\ge1009$ not dividing their product (last $4241$),
form the binary matrix with entry one for a nonsquare modulo $r$
and zero for a square. Its row rank is $319$. The exact loops
in \file{panels.py} and \file{quartics.py} use binary elimination
by cancelling the highest nonzero bit against a stored row with
that bit leading. Hence these square classes are independent.
For $B_5$ the two signs on pairs and on roots are independent and
exhaust the quadratic characters, since the flips are conjugate
and $S_5^{\rm ab}$ has order two. For $S_4$ there is just one sign.
Every nontrivial quotient of either group has a quotient of order
two. To see this,
quotient first by the image of the flips. What remains
is either a nontrivial quotient of $S_5$, or the original quotient
was elementary abelian. For $S_4$ use its normal subgroup list.
A nontrivial intersection with the preceding compositum would
therefore give a shared quadratic field. Induction proves the product.

\end{proof}
\section{Frobenius positions, degrees and the Tate conjecture over finite fields}
\label{sec:R7positions}
We give a local rank test, prove a multiplicative obstruction to
using algebraic numbers of small degree, and apply the latter to
the reductions of the threefold.

\subsection{Four vectors from a single Frobenius class}\label{ss:R7four}
Put $H_\ell=H^3_{\et}(Y_{\Qbar},\Ql)$. For a representation
$V_\ell$ let $s_\ell(V)$ denote the dimension over $\Ql$ of the
linear span of its Galois matrices. The threshold can be expressed using
the relative position of two lifts at the \emph{same} rational prime.

\begin{proposition}\label{prop:R7exact}
For the fixed fibre the following are the only possibilities.
\[
\begin{array}{c|ccc}
 &s_\ell(W)&s_\ell(H)&
 \dim_{\Ql}\operatorname{End}_{\GQ}(H_\ell)\\ \hline
 h_\ell=1&100&104&2\\
 h_\ell=2&52&56&3
\end{array}
\]
The entries remain the same on restriction to any open subgroup of
$\GQ$.
\end{proposition}
\begin{proof}
By \cref{thm:A,thm:B}, the absolutely simple constituents of
$W_\ell$ have dimensions $10$ or $4,6$. The elliptic constituent
$U_\ell$ is absolutely simple at every prime by the non-CM calculation
and Serre's theorem in \cref{sec:joint}, which apply to this projection
without a hypothesis on $W_\ell$. These projections have connected
algebraic monodromy. A finite-index subgroup is still dense in each
projection since a connected algebraic group is irreducible and is
covered by finitely many translates of the subgroup closure.
The dimensions distinguish the constituents. Over $\Qlbar$ the image
algebra on the sum is semisimple since its radical annihilates the
faithful semisimple module. By the structure theorem for semisimple
algebras its dimension is the sum of the squares of the distinct
simple dimensions, and the commutant has dimension the number of
summands. Both dimensions descend by linear algebra.
\end{proof}

Fix a lift $f\in\GQ$ of geometric Frobenius at $13$.
For $\ell\ne13$ let $A$ be its action on $H_\ell$, and for
$g\in\GQ$ write
\[
 B=\rho_{H_\ell}(g) A \rho_{H_\ell}(g)^{-1},\qquad
 Q_B=B+13^3 B^{-1}.
\]
Take any root $\lambda$ of $P_{13}$ in $\Qlbar$ and a nonzero
$\lambda$-eigenvector $v$ of $A$. By \cref{comp:galois} the ten
roots are distinct and none is a root of the rational quadratic
on $U_\ell$. Thus the line is intrinsic to $A$ on ordinary
cohomology. Put
\[
 k_\ell(\lambda,g)=
 \operatorname{rank}_{\Qlbar}
       [\,v,\ Q_B v,\ Q_B^2v,\ Q_B^3v,\ Q_B^4v\,].
\]

\begin{theorem}\label{thm:R7four}
If $v$ belongs to a simple block of dimension $2a$ in
\cref{eq:thmA}, then $k_\ell(\lambda,g)\le a$, with equality for
a dense open set of $g$ in the profinite topology. There is a single
$g$ attaining all these maxima simultaneously for every $\ell\ne13$
and every $\lambda$. In particular for \emph{any one} choice of
$\lambda$ at the prime under consideration,
\[
 s_\ell(H)>56
 \quad\Longleftrightarrow\quad
 \exists g\in\GQ,\quad
 v\wedge Q_B v\wedge Q_B^2v\wedge Q_B^3v\ne0 .
\]
\end{theorem}
\begin{proof}
The reciprocal pairs of $A$ on $W_\ell$ give five symplectic
planes. Indeed the alternating pairing can be nonzero only between
eigenvalues with product $13^3$, and is perfect on each block.
Thus the block containing $v$ is a sum of $a$ planes. On them
$Q_A$ acts by the corresponding distinct roots of $R_{13}$.
Conjugate the columns by $\rho_{H_\ell}(g)^{-1}$ and put
$w=\rho_{H_\ell}(g)^{-1}v$. If $w$ has nonzero components on $b$
planes, these components are independent, and the coefficient
matrix of the first $b$ columns in them is Vandermonde. Hence
$k_\ell=b$ and already the first $b$ columns are independent.

The symplectic group of the block acts transitively on its nonzero
vectors, by extension to symplectic bases. By \cref{thm:A} this
group acts independently on the block inside $G_\ell$. Consequently
nonvanishing of all $a$ components defines a nonempty Zariski open
condition on the connected $G_\ell$. It pulls back to an open
condition on $\GQ$ by continuity, and meets every open coset by
the density argument of \cref{prop:R7exact}. The Baire theorem on
the compact Hausdorff group $\GQ$ applies to the countably many
choices of $\ell$ and $\lambda$. Finally $a$ is five in the full
case and at most three otherwise. Apply \cref{prop:R7exact}.
\end{proof}

For the local families of \cref{cor:rows} the same proof on $W_\ell$
gives the four-vector test for full monodromy without identifying
$U_\ell$. More generally, for a direct sum of symplectic blocks
with independent symplectic actions, a common multiplier and a
simple reciprocal spectrum with distinct pair sums, the first $r$
columns give generic rank $\min(r,a)$ on a line in a block of
dimension $2a$. Thus the largest possible proper half-dimension
plus one suffices whenever that bound is known.

The existence of the simultaneous $g$ does not determine the maxima.
Already at $3$, choosing $g=1$ gives rank one, whereas a generic $g$
gives rank five, with identical characteristic polynomials for $A$
and $B$ in both experiments. This exhibits exactly the missing
information in a proposed comparison based only on individual good
Frobenius polynomials. The prime $13$ itself is covered by \cref{thm:B}(2).

\subsection{A sharp degree bound for multiplicative relations}
\label{ss:R7radical}
The next obstruction is independent of any comparison conjecture.
It allows an arbitrary number of factors of small algebraic degree,
with no bound on the degree of their compositum. For a field
$F\subset\Qbar$ and $n\ge2$ put
\[
 \mathcal D_{<n}(F)=
 \left\{z\in\Qbar^\times:
 z^m\in\left\langle b\in\Qbar^\times:[F(b):F]<n\right\rangle
                     \text{ for some }m\ge1\right\}.
\]
Here the brackets denote generation as a multiplicative group.

\begin{theorem}\label{thm:R7radical}
Let $L$ be a number field, $F=L^{\rm sol}$, and $g\ge5$. Suppose
that $2g$ distinct numbers
$\alpha_i,c/\alpha_i$ with $c\in L^\times$ have splitting group
$(\ZZ/2)^g\rtimes S_g$ over $L$, acting by all signed permutations.
Suppose the classes of $\alpha_i$ are independent in
$(\Qbar^\times/\langle c\rangle)\otimes_{\ZZ}\QQ$. Then
\[
 c^u\prod_{i=1}^g\alpha_i^{m_i}\in\mathcal D_{<2g}(F)
 \qquad\Longleftrightarrow\qquad
 m_1=\cdots=m_g=0
 \qquad (u,m_i\in\ZZ).
\]
The cutoff $2g$ is best possible.
\end{theorem}
\begin{proof}
Write $N$ for the even sign changes and $J=N\rtimes A_g$. This
group is perfect. Indeed $A_g$ is perfect, and commutators of
$A_g$ with pair flips generate $N$ since one can carry the pair
$\{i,j\}$ to $\{i,k\}$ by an even permutation, giving the flip
of $\{j,k\}$ in the commutator. The quotient of the full signed
group by $J$ is abelian. Intersecting the splitting field with
$L^{\rm sol}$ therefore leaves exactly $J$ as the group over $F$.

If the asserted membership holds, use a finite Galois extension
$M/F$ containing all the roots and all the finitely many factors
$b$ in a witnessing product. Write $\Delta=\Gal(M/F)$, which maps
onto $J$. In
\[
 D=(M^\times/\langle c\rangle)\otimes_{\ZZ}\QQ
\]
the classes of the $\alpha_i$ span the natural signed permutation
module $V\simeq\QQ^g$ inflated from $J$. The assumed independence
makes these classes a basis. There is a $\Delta$-equivariant
projection $D\to V$, obtained by averaging any linear retraction
over $\Delta$. This works even if $D$ has infinite dimension.

Every nonzero vector in $V$ has orbit of size at least $2g$.
For support of size $k<g$, the alternating group is transitive on
the $k$-subsets and every pattern of signs on that support occurs,
using an unused coordinate to adjust parity. The orbit thus has
size at least $2^k\binom gk\ge2g$. For full support the bound
$2^{g-1}\ge2g$ suffices. But the projected class of each $b$ has
orbit of size at most $[F(b):F]<2g$. All these projections vanish.
Applying the projection to the multiplicative identity in additive
notation gives $m_i=0$ for all $i$. The converse follows from
$c\in F$. Each $\alpha_i$ itself has orbit of size $2g$, which
proves sharpness.
\end{proof}

\begin{corollary}\label{cor:R7radical}
Fix $L$ and a Chebotarev class as in \cref{thm:weyl}. For relative
density one of its primes $p$, the quotient of \emph{any} two
distinct roots of $P_p$ lies outside $\mathcal D_{<10}(L^{\rm sol})$.
This holds simultaneously for all nonzero powers of the quotient.
In particular no scalar multiple of any subset of two or more
roots raised to a common positive power can be contained in the
combined root sets of polynomials of degrees at most nine over
$L^{\rm sol}$, even allowing separate root-of-unity factors.
\end{corollary}
\begin{proof}
Apply \cref{thm:weyl} and \cref{thm:R7radical} with $c=p^3$.
The exponent vector of such a quotient is $\pm2e_i$ or
$\pm e_i\pm e_j$ with $i\ne j$. It remains nonzero after taking
any nonzero power. Taking the ratio cancels the common scalar, and
torsion already belongs to the radical.
\end{proof}

Consequently at a hypothetical exceptional $\ell$ even a comparison
of \emph{one} ratio of two distinct eigenvalues of $D_4$ on a set
of positive upper density with products of numbers of degree at
most nine over a fixed $L^{\rm sol}$ is impossible. Both the
polynomials and the powers may vary with $p$. We use an embedding
of $\Qbar$ into $\Qlbar$ for this assertion. It gives an obstruction
to multiplicative constructions, with no claim about sums of the
generators. Local coefficients in $\Ql$ alone give no such bound
on degrees over $L^{\rm sol}$.

\subsection{All powers of the reductions over finite fields}
\label{ss:R7finite}
Write $Y_p$ for the smooth reduction of \eqref{eq:lift} at a good
prime $p\notin S_0$, and $\bar Y_p$ for its geometric fibre.
With $a_p=a_p(E)$ set
\[
 P^{\rm mid}_p(X)=P_p(X)(X^2-pa_pX+p^3),\qquad
 \delta_p=|\operatorname{disc} P^{\rm mid}_p|.
\]
We call a prime in this subsection admissible if the ten roots
of $P_p$ have full signed permutation group over $\QQ$, the
numbers $p,\alpha_1,\ldots,\alpha_5$ of \cref{thm:weyl} are
multiplicatively independent, and $E$ has ordinary reduction at $p$.

The rational principle of obtaining all powers from Frobenius
graphs and pairings goes back to work of Zarhin on ordinary K3
surfaces and cubic fourfolds~\cite{R7ZK,R7ZC}. See in particular
Milne's general regularity criterion~\cite[Theorem~5.1 and
Remark~5.2]{R7Milne}. We verify the required independence here for
the twelve-dimensional odd middle cohomology, retain explicit
denominators in the integral cycle map, and separate the rank-ten
part from external small-dimensional factors.

\begin{theorem}\label{thm:R7finite}
Admissible primes have relative natural density one in every fixed
Chebotarev class and include $13,17,23,37,43$. Fix any such prime.
For every $n\ge1$, every codimension $c$, every $\ell\ne p$ and
every finite extension $k/\FF_p$, the rational Tate conjecture
holds for $Y_p^n$ over $k$. More precisely, put
$k'=k\FF_{p^2}$. The cokernel of
\[
 \operatorname{CH}^c((Y_p^n)_k)\otimes\ZZ_\ell
 \ \longrightarrow\
 H^{2c}_{\et}(\bar Y_p^n,\ZZ_\ell(c))^{\operatorname{Gal}(\bar{\FF}_p/k)}
\]
is killed by
\[
                  [k':k]\,\delta_p^{\lfloor n/2\rfloor}.
\]
Every class fixed over some finite extension is fixed over
$\FF_{p^2}$, and its multiple by $\delta_p^{\lfloor n/2\rfloor}$
is algebraic there with integral $\ell$-adic coefficients. In
particular the geometric integral conclusion holds simultaneously
for all powers whenever $\ell\nmid p\delta_p$.
\end{theorem}
\begin{proof}
\emph{Independence.}
The first two conditions have the asserted density by
\cref{thm:weyl}. At $p>3$ a supersingular elliptic curve over
$\FF_p$ has trace zero by the Hasse bound and the criterion
$p\mid a_p$. Trace zero has density zero by the open image of $E$
and the argument of \cref{lem:measure} on $\GL_2$. This also gives
relative density zero in each fixed class. For the five specified
primes use \cref{comp:galois,prop:torus,tab:frob}. Independence of
$p,\alpha_i^2/p^3$ implies independence of $p,\alpha_i$ by squaring
a relation, and the five elliptic traces are $2,6,8,2,-8$.

Write $\beta,p^3/\beta$ for the other two roots of $P^{\rm mid}_p$. Their
$p$-adic valuations are $1,2$ in some order, by ordinarity, so
$p,\beta$ are multiplicatively independent by comparing the two
conjugates. Since $\beta$ has degree two, it belongs to
$\QQ^{\rm sol}$. Apply \cref{thm:R7radical} with $L=\QQ$ and
$c=p^3$ to any relation among $p,\beta,\alpha_1,\ldots,\alpha_5$.
The exponents of the $\alpha_i$ vanish first and then the other two
vanish. This excludes relations up to torsion as well, by taking a
power. In particular the twelve roots of $P^{\rm mid}_p$ are distinct and
$\delta_p\ne0$.

\emph{Middle slots.}
By smooth proper base change, comparison and \cref{thm:boundary}
the integral cohomology is free, with only one odd degree. The
even bases of algebraic classes and the pure middle diagonal of
\cref{cor:descent-eight} specialise over $\FF_{p^2}$. Indeed $K$ is
multiquadratic, unramified at these good primes, and the residue
degree divides two. Specialise cycles by taking closures over a
local ring above $p$ and using compatibility of the cycle class
with specialisation. The duality matrices remain unimodular.

After extension to $\FF_{p^2}$ the even factors therefore contribute
only Tate twists. Consider $2r$ middle slots after twist by $3r$.
Let $T$ denote geometric Frobenius at $p$ on the middle module
$H=H^3_{\et}(\bar Y_p,\ZZ_\ell)$, which has polynomial $P^{\rm mid}_p$.
Over a splitting field $T$ is diagonalizable with simple spectrum.
An eigenword in $H^{\otimes 2r}(3r)$ is fixed by some positive
power of $T$ precisely when each root occurs as often as its partner
$\lambda^*=p^3/\lambda$. Indeed the product of its letters divided
by $p^{3r}$ must be torsion, and the independence just proved
forces all six differences of multiplicities to vanish. Such a word
is fixed already at $p$. This proves the assertion on the field of
invariance, including on the integral lattice by torsion freeness.

\emph{Integral interpolation.}
Let $\mathcal O$ be the ring of integers of a finite splitting
extension of $\Ql$. All roots are $\ell$-adic units. Over its
fraction field put
\[
 e_\lambda=\prod_{\nu\ne\lambda}
                \frac{T-\nu}{\lambda-\nu},\qquad
 d_\lambda=(P^{\rm mid}_p)'(\lambda).
\]
Then $d_\lambda e_\lambda$ is an integral polynomial in $T$ over
$\mathcal O$. Let $P$ be the inverse pairing tensor, with the
sign chosen to give the identity endomorphism under duality.
The tensors $(T^j\otimes1)P$ are algebraic over $\FF_{p^2}$ by
the pure middle diagonal and the graphs of powers of the $p$-power
Frobenius morphism of $Y_p$, using pullback on the first factor.
Thus $d_\lambda(e_\lambda\otimes1)P$ is algebraic over the same
field with $\mathcal O$-coefficients.

For $x,y\in H\otimes\mathcal O$, suppressing the twist in the
pairing, the rank-one identity is
\[
 e_\lambda x\otimes e_{\lambda^*}y
 =\pm\langle x,e_{\lambda^*}y\rangle
                 (e_\lambda\otimes1)P .
\]
It follows by writing the two dual eigenlines in dual bases, since
all other eigenlines are orthogonal to the second line.
Multiplication by $d_{\lambda^*}$ clears the scalar denominator.
Consequently multiplication by $\delta_p$ makes this projected pair
algebraic with integral coefficients, since
$\prod_\nu d_\nu=\pm\delta_p$ and $\lambda\ne\lambda^*$.

Expand an integral invariant tensor as a sum of pure integral tensors
and apply the spectral projectors to each slot. The unbalanced
projections vanish on the total tensor. For each balanced word pair
the positions of reciprocal letters. The preceding identity on each
pair shows that multiplication by $\delta_p^r$ suffices, with
permutations of slots contributing at most a sign. There is no
division by a number of matchings. Faithful flatness of $\mathcal O$
over $\ZZ_\ell$, applied to the cokernel of the cycle map, removes
the scalar extension. The even bases and integral K\"unneth formula
give the exponent $\lfloor n/2\rfloor$. Finally, for a class fixed
over $k$, transfer the representing cycle from $k'$ to $k$.
Restriction of its class is the sum of the conjugates, giving the
factor $[k':k]$. Inverting $\ell$ gives the rational assertion.
\end{proof}

\begin{corollary}\label{cor:R7den}
In every assertion of \cref{thm:R7finite} one may replace $\delta_p$
by the smaller integer
\[
 b_p=|\operatorname{disc}(S_p)\,
         \operatorname{Res}(S_p,X^2-4p^3)|,\qquad
 S_p(X)=R_p(X)(X-pa_p).
\]
\end{corollary}
\begin{proof}
Write $u=p^3$ and let $s=\lambda+u/\lambda$. In the factorization
$P^{\rm mid}_p(X)=\prod_s(X^2-sX+u)$ the derivative at $\lambda$ is
$(\lambda-\lambda^*)\lambda^5 S_p'(s)$. Hence
\[
 d_\lambda d_{\lambda^*}
       =-u^5(s^2-4u)\,S_p'(s)^2 .
\]
The factor $u$ is an $\ell$-adic unit. The product of the squared
differences over the unordered pairs of roots of $S_p$ contains
all the factors of $S_p'(s)^2$ with multiplicities. The resultant
contains the remaining factor $s^2-4u$. Thus
$b_p/(d_\lambda d_{\lambda^*})\in\mathcal O$, as required in the
integral interpolation step. Multiplying over the six pairs gives
$\delta_p=u^{30}|\operatorname{disc}(S_p)|\, b_p$.
\end{proof}

In particular the dimension on $2r$ middle slots over every finite
extension is
\[
 \sum_{m_1+\cdots+m_6=r,\ m_i\ge0}
 \frac{(2r)!}{\prod_{i=1}^{6}(m_i!)^2}.
\]
Indeed a balanced word contains each of the two letters of pair
$i$ exactly $m_i$ times. The first values for $r=0,1,2,3,4$ are
$1,12,396,19920,1281420$. The discriminant factorisation and these
counts are checked in \file{check_tate.py} using \cref{tab:frob}.

\begin{corollary}\label{cor:R7external}
At every admissible $p$, let $k/\FF_p$ be finite, $\ell\ne p$,
and let $M$ be a rational $\ell$-adic Frobenius module over $k$
all of whose eigenvalues, viewed in $\Qbar$, belong to
$\mathcal D_{<10}(\QQ^{\rm sol})$. Denote the rank-ten part on the
geometric fibre by $W$. For a module $N$ let $N^{\rm per}$ be the
union of the fixed spaces of positive powers of Frobenius.
For all integers $t$ and $a\ge0$ one has
\[
 \big(W^{\otimes a}\otimes M(t)\big)^{\rm per}
 =
 \begin{cases}
  0 & a\ \text{odd},\\
  (W^{\otimes 2r}(3r))^{\rm per}\otimes
       M(t-3r)^{\rm per} & a=2r .
 \end{cases}
\]
The same identity holds with fixed spaces over $k$ throughout.
The first factor on the right is generated by rational algebraic
classes over $k$.
\end{corollary}
\begin{proof}
Put $f=[k:\FF_p]$. A contributing eigenword with letters
$\lambda_j$ from $W$ and eigenvalue $b$ from $M$ must have
$(\prod_j\lambda_j)^f b p^{-ft}$ torsion. By
\cref{thm:R7radical} all differences of multiplicities vanish.
Hence the balanced part is scalar $p^{3rf}$ before twist and the
assertion follows by direct sum over the eigenwords, even on
generalized eigenspaces of $M$. The balanced part is algebraic
by \cref{thm:R7finite}, projecting to $W$ by the specialised
rational correspondence in \ref{F1} and transferring to $k$ if
necessary.
\end{proof}

For example $M$ may be the cohomology of any product over $k$ of
smooth projective geometrically connected curves of genus at most
four and abelian varieties of dimension at most four. The degree-one
eigenvalues have degree at most eight over $\QQ$, and all the other
eigenvalues are products of these and powers of the field cardinality,
by K\"unneth and the exterior algebra description for abelian
varieties. This works for arbitrarily many factors and all their
powers. Thus the $W$-slots introduce no further obstruction to
algebraicity once the corresponding auxiliary Tate classes are
algebraic. This last assertion does not decide the auxiliary Tate
conjecture, nor does it separate the elliptic summand $U$ from
the auxiliary factors.

\begin{corollary}\label{cor:R7standard}
At every admissible prime and over every finite extension as in
\cref{thm:R7finite}, numerical equivalence and $\ell$-adic
homological equivalence agree for rational cycles on every
$Y_p^n$. The order of pole of its zeta function at the integer $c$
is the dimension of the codimension-$c$ space modulo numerical
equivalence. The Lefschetz standard conjecture holds on all these
powers.
\end{corollary}
\begin{proof}
Frobenius is semisimple on the even part by its finite order
after twists, and on the odd part by the simple spectrum. This
persists under tensor products and powers of Frobenius. Therefore
Poincar\'e duality restricts to a perfect pairing of complementary
fixed spaces after twist. Both are spanned by cycles by
\cref{thm:R7finite}, so a numerically trivial rational cycle has
zero class. Conversely a zero class pairs trivially. The rank of
a finite submatrix of intersection numbers is unchanged by scalar
extension, giving the dimension assertion by the cohomological
zeta formula and purity. For the final claim take the inverse
of a hard Lefschetz isomorphism for an ample class over the base
field. Extend it by zero on the other degrees. By duality and
K\"unneth it is an invariant correspondence class on $Y_p^{2n}$
and so is algebraic with $\Ql$-coefficients. Rational coefficients
suffice as well. Indeed the equations for composing with the
Lefschetz correspondence to give the two K\"unneth projectors
are rational linear equations modulo numerical equivalence.
These projectors are rational algebraic by Katz--Messing
\cite{KatzMessing}. Consistency descends by linear algebra, and
numerical equivalence detects the cohomological identities just
proved. If necessary compose on both sides with the projectors.
\end{proof}

\subsection{The first possible equation for a specialisation}
\label{ss:R7quad}
The finite-field result also gives a way to locate the obstruction
in characteristic zero. Put
\[
 Z_\ell=\operatorname{End}_{\GQ}(W_\ell)_{\operatorname{Tr}=0}.
\]
Here $Z_\ell$ is a vector space over $\Ql$, distinct from the ring
$\ZZ_\ell$. It has dimension zero or one by \cref{prop:R7exact}.
For $p\ne\ell$ of good reduction put
$Q_p=F_p+p^3F_p^{-1}$ on $W_\ell$. For $D\in Z_\ell$ set
\[
       z_j(p,D)=\operatorname{Tr}(D Q_p^j),\qquad 1\le j\le4 .
\]
These are coordinates obtained by pairing with ordinary Frobenius
correspondences, independent of the lift. Fix an embedding of
$\Qbar$ in $\Qlbar$ to interpret coefficients.

\begin{theorem}\label{thm:R7quad}
Suppose $0\ne D\in Z_\ell$. Fix a number field $L$ and a prime
$p\ne\ell$ with full signed group over $L$ as in \cref{thm:weyl}.
Write $F=L^{\rm sol}$. The following assertions hold.
\begin{enumerate}
\item The four $z_j(p,D)$ are linearly independent over every
extension of $F$ of degree less than ten. This degree threshold is
sharp.
\item The ten products $z_i(p,D)z_j(p,D)$ with $1\le i\le j\le4$
are linearly independent over $F$. The space of homogeneous cubic
relations over $F$ has dimension exactly ten.
\item For $L=\QQ$ one may take $p=13$ or any of the $156$ primes of
\cref{thm:signed156}. On any subset of these primes different from
$\ell$, all products obtained by taking one of the ten quadratic
monomials at each prime are linearly independent over $\QQ^{\rm sol}$.
\end{enumerate}
\end{theorem}
\begin{proof}
Only the split case is relevant. Its commutant is spanned by the
two projectors. Up to a nonzero common scalar $D$ is the projector
onto the four-dimensional block minus $2/5$ times the identity.
Order the five roots $r_i$ of $R_p$ corresponding to reciprocal
pairs. Each pair is inside one block since the restricted pairing
is perfect and the spectrum simple. On the five planes the values
of this normalised $D$ are the coordinates of
\[
 v_{ab}=e_a+e_b-\tfrac25\mathbf1\in V,\qquad
 V=\{x\in\Qbar^5:\ \sum x_i=0\}
\]
for some $a<b$. On $V$ the map
$T:x\mapsto(2\sum_i r_i^j x_i)_{1\le j\le4}$ is an isomorphism
by the Vandermonde determinant including row zero. Thus the moment
point in projective space is $[Tv_{ab}]$. Conjugation permutes
these ten points by the action on the pairs. They are distinct
since the multiplicities two and three identify the two entries.
Over $F$ the group on the pairs is $A_5$, by the perfect subgroup
calculation in \cref{thm:R7radical}.

Over an extension of degree less than ten the subgroup on the five
letters has order greater than six. If it is transitive it contains
a five-cycle. The translates of an unordered pair by this cycle
form a pentagon. A functional on $V$ represented by weights of sum
zero and vanishing on its five centred edges has opposite weights
at adjacent vertices, so is zero. If the subgroup is intransitive,
a partition $2+3$ would give order at most six. Hence the subgroup
fixes a point and is the full $A_4$, by its size. An edge orbit is
then a star or the complete graph on the other four vertices.
Opposite weights on every edge, together with the zero sum, again
force all weights to vanish. Thus each orbit spans $V$. A relation
over the extension would have to vanish on that entire orbit after
applying $T$. This proves the first assertion. Over the field of
definition of one projective point, of degree ten, linear relations
exist.

For quadrics, a relation over $F$ vanishes at all ten points.
Pull it back by $T$ and write it as a symmetric matrix $A$ with
$A\mathbf1=0$, extending from $V$ by projection along $\mathbf1$.
Then $A_{ii}+2A_{ij}+A_{jj}=0$ for $i\ne j$. Summing over $j\ne i$
gives $A_{ii}=-\operatorname{Tr}A$ for every $i$, hence $A=0$.
This argument works over the algebraic closure, so the ten
evaluations on quadrics are an isomorphism. For cubics the rank
is still ten by multiplying quadrics by a linear form nonvanishing
at the points. The kernel is defined over $F$ by Galois descent
of the set of points (equivalently, its reduced row echelon basis
is fixed). Its dimension is $20-10$. These arguments are homogeneous,
so the initial scalar of $D$ need not be algebraic.

For the last assertion the action over $\QQ^{\rm sol}$ contains
independent copies of $A_5$ by \cref{thm:signed156} and perfectness
of their direct product. Thus the orbit consists of the entire
grid of points. The evaluation matrix is the tensor product of the
invertible quadratic evaluation matrices, hence invertible.
\end{proof}

In particular, to prove $s_\ell(H)>56$ for $\ell\ne13$ it would
suffice to obtain \emph{one} nonzero homogeneous quadratic form
over $\QQ^{\rm sol}$ that vanishes on the moment image of $Z_\ell$
at $13$. In degree three such a test is ineffective. The identities
of individual characteristic polynomials alone do not supply a
quadratic constraint. For example each of the ten possible centred
projectors commutes with $F_{13}$, yet their evaluations admit no
common nonzero quadric.

\begin{corollary}\label{cor:R7charzero}
At any coefficient prime, full rank-ten monodromy is equivalent
to the rational Tate conjecture for codimension three on $Y^2$
over $\QQ$. If the exceptional case occurs, the cokernel of this
rational cycle map has dimension exactly one. Each class in the
middle endomorphism space becomes algebraic at every admissible
reduction different from $\ell$, with $\Ql$-coefficients.
\end{corollary}
\begin{proof}
In $H^6(Y^2)(3)$ the even slots are algebraic over $K$ by
\cref{cor:descent-eight}. Their rational invariant combinations
descend by averaging. The only remaining slots identify with
$\operatorname{End}(H_\ell)$ by duality. The two projectors
are algebraic over $\QQ$. Every algebraic correspondence defined
over a finite extension acts on Betti middle cohomology by a
rational matrix that, at $3$, commutes with an open subgroup.
By \cref{prop:R7exact} and full monodromy at $3$ this matrix lies
in the span of the two rational projectors after scalar extension.
It lies there already over $\QQ$ by linear algebra. Comparison
for cycle classes gives the same assertion at $\ell$, including
for linear combinations with $\Ql$-coefficients. The claimed
dimension now follows from \cref{prop:R7exact}. Specialise an
invariant class by smooth proper base change and apply
\cref{thm:R7finite}. This last operation produces cycles on the
reduction, without lifting them to characteristic zero.
\end{proof}

\subsection{Testing classes on every power at one reduction}
\label{ss:R8quad}
The moment obstruction extends to every Tate class on every power,
even after discarding the part known to be algebraic. There are two
possible representations on the ten choices of a block that matter
for this test. Both recover the moment point, one by linear operations
and the other by squaring. We begin with the latter.

\begin{proposition}[The two primitive exterior powers]\label{prop:R8primitive}
Put $V_j=(\bigwedge^{2j}W_\ell)(3j)$ for $0\le j\le 5$ and let
$V_j^0$ be the kernel of contraction by the alternating form for
$j=1,2$. These kernels have dimensions $44,165$. For either $j$,
\[
 \dim(V_j^0)^{\GQ}=h_\ell-1.
\]
The same holds on restriction to any open subgroup. Exterior squaring
followed by primitive projection takes the nonzero fixed vectors in
$V_1^0$ to nonzero fixed vectors in $V_2^0$. The reverse map uses
exterior squaring, symplectic duality $V_4\simeq V_1$ and primitive
projection.
\end{proposition}
\begin{proof}
In a symplectic basis let $p_i=e_i\wedge f_i$ for $1\le i\le5$,
with twists understood. Write $P=\sum_i p_i$. Contraction is
normalised by $p_i\mapsto1$. On degree four it takes $p_i p_j$
to $p_i+p_j$ for $i\ne j$, using juxtaposition for exterior product.
On $P\wedge\bigwedge^2 W_\ell$ it is an isomorphism onto degree
two, with twists adjusted. Indeed contraction of $P b$ gives
$3b+P\,\mathrm{contr}(b)$ by the basis formula. This proves the
dimensions and gives the projection along multiples of $P$.

By \cref{thm:A,thm:B} and \cref{prop:lat-fft}, in the full case
the exterior invariants in these degrees are generated by $P,P^2$,
respectively. In a splitting let $I$ index the two planes of the
smaller block and put $A=\sum_{i\in I}p_i$, $B=P-A$. The invariant
spaces are spanned by $A,B$ and by $A^2,AB,B^2$, respectively.
All these elements are fixed with the indicated twists. The derived
groups are unchanged over finite extensions. Primitive generators are
\[
 d_I=A-\tfrac25P,\qquad
 b_I=\tfrac32 A^2-AB+\tfrac12 B^2 .
\]
In the basis $p_i p_j$ the coefficients of $b_I$ are $3,-1,1$
according as $|I\cap\{i,j\}|=2,1,0$. The sum on every star
(all pairs containing one given letter) is zero, as required.
The primitive part of $d_I^2$ is $b_I/3$, by subtracting a multiple
of $P$ in the exterior algebra. Under duality normalised by
$\prod_{j\ne i}p_j\mapsto p_i$, the coefficient of $p_i$ from
$b_I^2$ is $-6$ for $i\in I$ and $10$ otherwise. Its primitive part
is $-16d_I$.
\end{proof}

For a number field $L$ let $F_L$ be the compositum in $\Qbar$ of the
finite Galois extensions of $L$ whose Galois groups have no composition
factor isomorphic to $A_5$. It contains $L^{\rm sol}$. We fix
$\Qbar\hookrightarrow\Qlbar$. If $R_p$ has group $S_5$ over $L$,
its group over $F_L$ is exactly $A_5$. Indeed finite composita
preserve the defining exclusion, by the exact sequence for a
compositum whose kernel is a normal subgroup of one factor.
The intersection with the splitting field thus gives at most the
sign quotient, and the quadratic field is already included. The
same argument gives $A_5^t$ for a joint group $S_5^t$, by projecting
the perfect simple factors to any allowed quotient.

Fix $n,c$ and write $\mathcal A^c$ for the rational Betti span of
algebraic classes on $Y_{\Qbar}^n$ of codimension $c$. Use comparison
and smooth proper base change throughout. For good $p\ne\ell$ let
$\mathcal B_p$ consist of rational cycles of codimension $3n-c$ on
$\bar Y_p^n$ orthogonal to all specialisations of $\mathcal A^c$.
This orthogonality is given by intersection numbers. For an
$\ell$-adic class $x$ of degree $2c$ and twist $c$ fixed by an
open subgroup of $\GQ$, put
\[
 \mathcal I_p(x)=\{\langle\mathrm{sp}_p x,\mathrm{cl}(y)\rangle:
                       y\in\mathcal B_p\}\subset\Ql .
\]
Take all spans and ratio fields in $\Qlbar$, using the fixed
embedding for $F_L$. In particular there is no assumption that
$F_L$ lies in $\Ql$. For $m\ge1$ put
$H_{p,m}(x)=\dim_{F_L}\langle \mathcal I_p(x)^m\rangle_{F_L}$,
where the power means products of $m$ possibly different elements.
These dimensions depend only on the class modulo
$\mathcal A^c\otimes\Ql$ and are unchanged by a common nonzero scalar.
The use of rational intersections is related to the rational structures
studied in~\cite{R8MilneRational}. Here the test uses classes on a
specified threefold and requires no conjecture on rational structures.

\begin{theorem}[A specialisation criterion in every codimension]
\label{thm:R8spec}
Suppose $p\ne\ell$ is good and $R_p$ has group $S_5$ over $L$.
If $x\notin\mathcal A^c\otimes\Ql$, then
\begin{equation}\label{eq:R8bounds}
 H_{p,1}(x)\ge4,\qquad H_{p,m}(x)\ge10\quad(m\ge2).
\end{equation}
The field over $F_L$ generated by ratios of elements of $\mathcal I_p(x)$
with nonzero denominator contains the degree-ten field of the
unordered pair selected by $D_4$ among the roots of $R_p$.
The same assertions hold using only a finite list of complementary
cycles made from even classes, pairings, the two projectors and
Frobenius. In particular one can use $p=13$ for $L=\QQ$ and
$\ell\ne13$.
\end{theorem}

\begin{proof}
\emph{The algebraic subspace.}
In each K\"unneth component use the algebraic bases in the even
slots from \cref{cor:descent-eight}. In the middle slots use the two
projectors of \ref{F1}. The space $\mathcal A^c$ is spanned by the
even basis products and all separate pairings of $W$ and $U$ on
the remaining slots. These products are algebraic by the pure
middle diagonal and the projectors. Conversely, every algebraic
class is fixed over a finite extension at coefficient prime $3$.
The full derived group there and \cref{prop:lat-fft} put its Betti
class in the indicated span after scalar extension. Membership
descends to $\QQ$ by rational linear algebra.

At $\ell$ the derived group on the middle part is the product of
the group in \cref{thm:A} on the blocks, taking its derived subgroup,
and $\SL(U_\ell)$. Indeed the projections are surjective on Lie
algebras of the derived groups, and the simple factors of the first
have no quotient isomorphic to $\mathfrak{sl}_2$. Use the non-CM
argument in \cref{prop:R7exact} and the Lie algebra form of Goursat's
lemma. Thus only the split case need be considered. After choosing
even dual classes, projecting slots and contracting against a dual
basis of the $U$-invariants we obtain a tensor
$z\in W_\ell^{\otimes 2r}(3r)$ fixed by
$\Sp(D_4)\times\Sp(D_6)$ and not fixed by $\Sp(W_\ell)$.
Indeed the $U$-invariants are spanned by pairing products and their
pairing is perfect by complete reducibility, with rational Gram
matrix. All test cycles below on these $2r$ slots are extended to
complementary cycles by these same operations.

\emph{Separating the two blocks.}
Let $r_1,\ldots,r_5$ be the roots of $R_p$. On $W_\ell$,
$Q_p=F_p+p^3F_p^{-1}$ has five mutually orthogonal symplectic
planes with these eigenvalues. To see simplicity, a repeated root
within a reciprocal pair would give $r_i^2=4p^3$, impossible by
irreducibility of $R_p$. As in \cref{thm:R7quad}, let $I$ label
the two planes in $D_4$. For every two-subset $J$ let $A_J$ be
the projector to its planes. It is the sum for $i\in J$ of
\[
                \prod_{k\ne i}\frac{Q_p-r_k}{r_i-r_k}.
\]
These are correspondences with coefficients in the splitting field.
Use the graph of Frobenius and the characteristic polynomial to
express the inverse on $W$.

Choose a matching on the $2r$ slots and mark each edge by one of
two colours. Let $y_J$ be the product of inverse pairings projected
by $A_J$ or $1-A_J$ according to these colours. The identity here
acts on $W$. The $y_I$ span the block invariants by
\cref{prop:lat-fft}. Permuting the planes by any symplectic basis
permutation $s$ sends $y_I$ to $y_{sI}$. For at least one marked
matching the values $\langle z,y_J\rangle$ are nonconstant in $J$.

For the last assertion, suppose every such function were constant.
Then $\langle z,y\rangle=\langle z,sy\rangle$ for every block
invariant $y$ and every plane permutation $s$. In symplectic bases
on the planes these equations, the block invariant span and the
full invariant span are all defined over $\QQ$, by the pairing
formulas. It suffices to prove the inclusion of the solution space
in the full invariant span over $\RR$, by scalar extension of
linear systems. On real block invariants the tensor pairing is the
Euclidean inner product up to an overall sign. In fact the matrix
of the alternating form in this basis is itself symplectic and
block diagonal, so its tensor power fixes $z$. Taking $y=z$ gives
$\|sz-z\|^2=0$. Hence $z$ is fixed by all plane permutations and
by the block groups for every partition. They generate the full
symplectic group Zariski densely. In the identification
$\mathfrak{sp}(W)\simeq\operatorname{Sym}^2 W$ every term involving
one or two planes belongs to the Lie algebra on some pair of
planes. This proves the assertion.

\emph{Two explicit projections.}
Subtract the mean of the ten $y_J$. The differences are orthogonal
to every full invariant, since permutations fix that space pointwise.
Write $f_J$ for their pairings with $z$. This nonzero vector has
sum zero and is constant on the three orbits of the stabiliser of
$I$. Thus it is a linear combination of
\[
 u_I(J)=|I\cap J|-\tfrac45,\qquad
 w_I(J)=
 \begin{cases}
 3& J=I,\\
 -1& |I\cap J|=1,\\
 1& J\cap I=\varnothing .
 \end{cases}
\]
The two parts are separated by rational operations commuting with
permutations. Indeed if $a_i=\sum_{J\ni i}f_J$, the first part at
$J=\{i,j\}$ is $(a_i+a_j)/3$. The second is the remainder. This
follows since the star sums of $u_I$ are $3v_I(i)$, with
$v_I=\mathbf1_I-\tfrac25\mathbf1$, and those of $w_I$ are zero.

Choose a nonzero part $g$. Apply the ten linear functionals
\[
               g\longmapsto\sum_{J=\{i,j\}}(r_i+r_j)^k g_J,
                 \qquad 0\le k\le9 .
\]
The outputs belong to $\mathcal I_p(x)$. Indeed perform the same linear
operations on the cycles before pairing. Fix rational cycle
representatives of the even classes, the pairings, the projectors
to $U,W$ and the powers of $Q_p$ beforehand. Expand each marked
matching using these representatives as formal symbols, with
coefficients in the splitting field over $\QQ$. Every automorphism
of that field permutes the labels simultaneously in the projectors
and in the weights. Mean subtraction and the star projection commute
with these permutations. The sum defining each output therefore has
rational coefficients even before passing to cycle classes. This is
descent of coefficients only, with no assertion that the individual
cycles are defined over $\FF_p$. The mean subtraction puts
them in $\mathcal B_p$. No automorphism of the coefficient field is
applied to $z$. The displayed matrix $M$ is invertible. Two
different pairs with equal sums must be disjoint, and interchanging
one letter with the fifth letter under $S_5$ then contradicts
distinctness of the roots.

\emph{The ranks.}
The output is a nonzero scalar times $Mu_I$ or $Mw_I$. Discard
that scalar, which need not be algebraic. Over $F_L$ the conjugates
of the remaining vector are the ten vectors indexed by all $I$.
The dimension of the span of its coordinates over $F_L$ is the
rank of the matrix of conjugate rows over the splitting field,
by separability. More explicitly, take a finite Galois extension
$E_0/F_L$ containing the coordinates after removal of the scalar.
Tensor the map sending the standard basis to those coordinates with
$E_0$. The isomorphism
$E_0\otimes_{F_L}E_0\simeq\prod_{\tau\in\Gal(E_0/F_L)}E_0$,
$x\otimes y\mapsto(x\tau(y))_\tau$, yields precisely the matrix of
conjugate rows, possibly with repetitions. Its rank is unchanged by
this field extension. This applies also to homogeneous monomials,
for which the common scalar is raised to the common degree.
The vectors $u_I$ span a four-dimensional space, since they are
the images of the $v_I$ under the injective map sending a vector to
its pair sums. The $w_I$ span the five-dimensional kernel of star
sums. In fact the incidence matrix $N$ of letters against pairs
satisfies $NN^t=3\,\mathrm{id}+\mathbf1\mathbf1^t$, and the
matrix with columns $w_I$ is
$6(\mathrm{id}-N^t(NN^t)^{-1}N)$, as is seen entrywise.

Quadratic evaluation on the $u_I$ has rank ten by the computation
on $v_I$ in \cref{thm:R7quad}. For $w_I$ the ten coordinate
squares already give an invertible matrix, with entries
$1+8\,\mathbf1_{I=J}$. The ranks remain ten in higher degrees by
multiplication by a linear form avoiding the ten points. This
proves \eqref{eq:R8bounds}. Both sets of ten projective points
are distinct by their entries. Their fields of definition over
$F_L$ therefore equal the fixed field of the stabiliser of $I$,
which proves the assertion on ratios.
\end{proof}

\begin{corollary}[Lifting from one reduction]\label{cor:R8lifting}
Keep the hypotheses of \cref{thm:R8spec}. If $\mathrm{sp}_p x$
belongs to the $\Ql$-span of at most three rational cycle classes
on $\bar Y_p^n$, then $x$ is algebraic with $\Ql$-coefficients.
More precisely, suppose
\[
 \mathrm{sp}_p x=\sum_{i=1}^s c_i\,\mathrm{cl}(t_i),\qquad
 s\le3,\quad t_i\in\CH^c(\bar Y_p^n)\otimes\QQ ,
\]
where the $c_i\in\Ql$ are linearly independent over $\QQ$.
Each $t_i$ lifts modulo numerical equivalence to a rational cycle
on $Y_{\Qbar}^n$. For admissible $p$ it also lifts modulo
$\ell$-adic homological equivalence.
\end{corollary}
\begin{proof}
All complementary intersections with $t_i$ are rational. Hence
$H_{p,1}(x)\le3$ and the theorem proves algebraicity of $x$.
Choose a rational basis of $\mathcal A^c$ with rational algebraic
dual classes in complementary degree. These exist by perfectness
on the full invariant spaces at coefficient prime $3$, using
complete reducibility and the description of $\mathcal A^c$ in
the proof. The projector constructed from these dual classes
specialises to a rational algebraic projector $e$. For any rational
complementary cycle $b$ on the reduction,
\[
 0=\sum_i c_i\deg\big((t_i-e t_i)\cdot b\big).
\]
Independence gives numerical triviality of each difference.
For clarity, if the basis and its dual are $a_j,a_j^\vee$, the cycle
$\sum_j\deg(t_i\cdot\mathrm{sp}_p a_j^\vee)\,a_j$ has rational
coefficients and specialises to $e t_i$ in cohomology. This supplies
the asserted lift for each individual $t_i$.
For admissible $p$ use \cref{cor:R7standard} over a common finite
field of definition.
\end{proof}

\begin{corollary}[Simultaneous bounds]\label{cor:R8grid}
Take $t$ good primes different from $\ell$ with joint group $S_5^t$
on their quintics over $L$. If $x$ is as in \cref{thm:R8spec}
and is not algebraic, the field generated over $F_L$ by the ratios
at all these primes contains a subextension of degree $10^t$.
For positive integers $m_p$ the span of
$\prod_p\mathcal I_p(x)^{m_p}$ over $F_L$ has dimension at least
$4^{t_1}10^{t-t_1}$, where $t_1$ counts the $m_p=1$.
With $L=\QQ$ one can take all $156$ primes of \cref{thm:signed156}
in the exceptional case. For any fixed $L$ one can take arbitrarily
many primes in any prescribed Chebotarev class.
\end{corollary}
\begin{proof}
The group $A_5^t$ over $F_L$ gives the whole grid of conjugates.
The ratio fields therefore contribute the product of their degrees.
Use a nonzero output at each prime in the proof of
\cref{thm:R8spec}. After discarding one common scalar for the
products, the evaluation matrix is the tensor product of the
individual matrices of conjugate rows. The ranks multiply.
Use \cref{thm:B}(2) to exclude $\ell$ from the explicit list
and \cref{thm:weyl} successively over the preceding composita
for the final assertion.
\end{proof}

The bounds are sharp if a splitting occurs. Take $d_I$ of
\cref{prop:R8primitive}, meaning the globally defined centred
rank-four projector under duality. At $p$ its ten conjugate
expressions in the plane projectors span a space of dimension at
most four. Each plane projector is a polynomial in Frobenius with
algebraic coefficients. Its pairings with rational cycles are
therefore algebraic and conjugate by permuting the planes.
The conjugate-row argument gives upper bounds four in degree one
and ten thereafter. The same argument gives five in degree one
for $b_I$, since the columns $w_I$ have rank five. For the lower
bound five take the complementary plane bivectors in the four
slots, paired in the exterior algebra. Their Gram matrix on the
$p_i p_j$ is a nonzero scalar times the identity in symplectic
coordinates. Subtract the mean and use the ten rational combinations
given by $M$ above. This gives $Mw_I$ up to a common scalar.
For $d_I$ the same upper bounds multiply on a grid.

\begin{remark}[Recovering the four moments]\label{rem:R8four}
The preceding tests also give the projective point of
\cref{thm:R7quad} by operations of degree at most two on the
intersection values. In the first case take the star sums of $g$.
In the second take the star sums of its entrywise square and
subtract their mean. For $w_I$ these sums before centring are
$4+8\mathbf1_I(i)$. Thus either procedure returns $v_I$ up to a
nonzero scalar. Apply the map $T$ of \cref{thm:R7quad}. The
resulting four expressions are rational in the sense of having
rational coefficients in the ten outputs $Mg$: the inverse
Vandermonde change of coordinates, star sums and final moments
together are unchanged by simultaneous permutation of all labels.
There is no linear replacement on the whole second configuration.
A linear map taking every $w_I$ to a multiple of $v_I$ must
annihilate them all, since the four $w_I$ in each star sum to
zero and the four corresponding $v_I$ are independent.
This explains why a second degree is needed already in four slots.
The reduction gives no extra quadric vanishing at the selected
point. The lifting criterion only requires these implications in the split case.
\end{remark}

\subsection{Removing the elliptic ordinarity condition}
\label{ss:R8ruled}
For rational cycle classes the condition on $E$ in
\cref{thm:R7finite} can be removed. A separate geometric input is
important here. An abstract identification of two representations
does not transfer algebraic endomorphisms between their realisations.

\begin{lemma}\label{lem:R8ruled}
Over $\Qbar$ there are rational algebraic correspondences inducing
mutually inverse maps between $U_\ell(1)$ and $H^1_{\et}(E_{\Qbar},\Ql)$
for all $\ell$. The maps on these summands specialise to inverse maps
at every simultaneous good reduction, for $\ell\ne p$.
\end{lemma}
\begin{proof}
We use the four-row case of the ruled correspondence
\cite[Theorems~A and B, Sections~2 and 6]{R8Ruled}.
We explain passage between models and the issue of the open set
in that result. Adjoin the $\gamma_i$ of \ref{F1} and take the
normalised parameters $h_i=a_i/\gamma_i$. Replacing $z_i$ by the
coordinate $\gamma_i z_i$ puts the double cover into the form
of equation~(1) of that paper at $t=1$, since the product of the
new coordinates is one. The quartic curve of its equation~(2)
for four rows is the elliptic curve in \cite[Sections~5--6]{SevenX},
using the change of coordinates of \cite[Section~6]{R8Ruled}.
In particular on the fixed fibre its geometric model is $E$.

Let $q$ be the finite quotient from our separate-root cover to
the singular double cover, and $\pi$ the resolution used in
\cite[Section~2]{R8Ruled}. Pullback by $q$ identifies cohomology
downstairs with invariants of $\ker\chi$, by exactness of taking
finite group invariants in characteristic zero. Pullback by $\pi$
identifies the anti-deck parts by the branch separation argument
there. These identifications are induced between the two smooth
models by a cycle. Take the closure of the fibre product over the
open where $\pi$ is an isomorphism. Its action on $q^*a$ is
$(\deg q)\pi^*a$ by projection formula, since the two pullbacks
of $a$ agree on the closure. The anti-deck and inversion-invariant
part is precisely $U$ by \ref{F1}. Thus on the generic fibre the
cited correspondence, composed with these operations and the
projectors, gives the required map. The transpose with respect to
the two alternating forms gives its inverse up to a nonzero rational
factor, since both spaces have dimension two. This factor can be
computed on rational Betti cohomology after embedding a field of
definition into $\CC$.

The fixed parameters need not lie in the smaller open used to
construct the ruled cycle. Work over $\Qbar$ and take a curve of
normalised parameters through the fixed point with generic point
in that open, for example a general affine line restricted to the
parameter space. The separate-root cover and the quartic curve
are smooth proper families locally at the fixed point. Indeed the
row roots are distinct, the transversal products are excluded, and
the four quartic roots are then distinct. The $U$-projector extends
there. Specialise the two composed correspondences along this curve,
passing to a finite cover and a local discrete valuation ring if
necessary. Compatibility of cycle classes with specialisation and
smooth proper base change preserve both inverse identities in
cohomology. This argument needs good models only for the source
and target of the composed maps. Specialising once more over a
local ring of a number field above $p$ proves the second assertion.
\end{proof}

\begin{theorem}\label{thm:R8ss}
Assume $p\notin S_0$ and $P_p$ has full signed group over $\QQ$.
On every power of $Y_p$ over every finite extension the rational Tate
conjecture and all conclusions of \cref{cor:R7standard} hold for
every $\ell\ne p$. The homological lifting conclusion of
\cref{cor:R8lifting} therefore holds at these reductions too.
Among the $156$ signed cases of \cref{thm:signed156}, those newly
covered with supersingular elliptic factor are
\[
                      151,\ 263,\ 311,\ 691,\ 811,\ 823 .
\]
\end{theorem}
\begin{proof}
First $p,\alpha_1,\ldots,\alpha_5$ are multiplicatively
independent. A nonzero exponent at one $\alpha_i$ would, by a
single flip, make $\alpha_i^2/p^3$ torsion. Transitivity would
place all the roots in the compositum of a quadratic and a
cyclotomic field, contradicting the signed group. Thus the ordinary
case is already covered by \cref{thm:R7finite}.

Otherwise $a_p(E)=0$, so the square of Frobenius on $U$ is
$-p^3\,\mathrm{id}$. Work over the geometric finite-field fibre.
A middle eigenword fixed after twist by some power of Frobenius
has balanced $W$-letters, by the same independence after taking
fourth powers. Its number of $U$-letters is even. The balanced
$W$-part is algebraic by the spectral interpolation in the proof of
\cref{thm:R7finite}, using only $P_p$ on $W$ and rational coefficients.
On any two $U$-slots the entire twisted tensor space identifies
with endomorphisms. By \cref{lem:R8ruled} and Tate's endomorphism
theorem over $\FF_{p^2}$ \cite{R8Tate66}, these are all spanned
by algebraic correspondences with $\Ql$-coefficients, since
Frobenius over that field is scalar on $H^1(E)$. Pair the $U$-slots
arbitrarily and take products. With the even bases this proves
geometric algebraicity, and transfer proves the assertion over
any finite extension by division by the extension degree.
Frobenius is semisimple on each summand, so the proof of
\cref{cor:R7standard} applies verbatim.

For the list, enumerate the primes in \cref{thm:signed156}
and sum the quadratic character of
$\tfrac{10}7 x(x-1)(x-\tfrac{35}3)$ over $\FF_p$, as in
\file{code/r8quad/check_quad.py}. We obtain zero exactly at the
six primes displayed. No new integral annihilator for these primes
is asserted.
\end{proof}

\section{Scope and open questions}
Does the rank-ten representation remain irreducible at every
coefficient prime? The four-vector criterion in \cref{thm:R7four}
needs relative positions of eigenlines. Individual Frobenius
polynomials determine neither these positions nor the rank of the
indicated matrix. The lifting test of \cref{cor:R8lifting} leaves
open whether the required short expression at $13$ exists for every
class. Algebraicity of the reduction alone gives no such bound.

Can one determine the actual integral cokernel at primes dividing
$[k\FF_{p^2}:k]\,b_p$ in \cref{thm:R7T}? The bound is an
annihilator. It does not prove that a nonzero cokernel occurs.
For supersingular elliptic reduction, \cref{thm:R8ss} transfers
endomorphisms through rational correspondences. The denominators
of these correspondences and a corresponding integral bound remain
to be determined.

\section{Code and reproducibility}\label{sec:code}
The reproducibility supplement \cite{CodeZenodo} has the reserved
Zenodo DOI \href{https://doi.org/10.5281/zenodo.25883853}{10.5281/zenodo.25883853}. The DOI becomes
active upon publication of the deposit.
\par\smallskip
For a direct computation of \cref{tab:frob}, use the split torus sums
in \cref{ss:data} for $1\le r\le5$, count the elliptic curve over the
prime field and iterate $a_{p^r}=a_p a_{p^{r-1}}-p a_{p^{r-2}}$
with initial value $a_1=2$. Compute the first five elementary symmetric
functions by Newton's identities and recover the remaining coefficients
by \ref{P2}. The accompanying programs \file{code/exact/split.cpp} and
\file{code/exact/verify.py} implement integer convolution and recovery.
The modular tests in \cref{comp:galois} can be checked by factoring
the given polynomials over the indicated finite fields.
The three boundary matrices and the involution calculations in
\cref{thm:boundary} are generated by \file{code/unified/boundary.py}.

For the additional tests $17\le p\le997$ compile
\file{code/levels/blocks.cpp} as C++17 and give it the prime arguments
in increasing order. Its output contains $p$ and the five scaled
coefficients of \cref{thm:fourlevels}. The script
\file{code/levels/restore.py} recovers the quintics. The cases through $43$ are also determined by \cref{tab:frob}. The joint group
checks use \file{code/fields/panels.py} and
\file{code/fields/quartics.py}. The latter checks concern the
recorded coefficients. All formulae needed to recompute them from
the four rational rows are given in \cref{sec:digits}.
The programs \file{code/r7span/check_tate.py} and
\file{code/r8quad/check_quad.py} give checks of the pairing counts
and the rank tests. The powers and the extensions in the two main
theorems have no computational cutoff.

\section*{Provenance}
OpenAI ChatGPT and Codex assisted with mathematical development,
editing, calculations and review. The proofs are written mathematical
arguments. They have not been formally verified.


\begin{thebibliography}{99}
\bibitem{SevenVIII}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{Cyclic hyperplane periods, their Hodge numbers and the differential rank of products of
trinomial coefficients} (Seven Lines~VIII),
Hexagon preprint 2612.10034v1, 28 December 2026.
\extlink{https://hexagonmath.org/pdf/2612.10034v1}{hexagonmath.org/pdf/2612.10034v1}.

\bibitem{SevenIX}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{Boundary terms and Frobenius traces for cyclic hyperplane arrangements} (Seven Lines~IX),
Hexagon preprint 2612.10033v1, 28 December 2026.
\extlink{https://hexagonmath.org/pdf/2612.10033v1}{hexagonmath.org/pdf/2612.10033v1}.

\bibitem{SevenX}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{Reciprocal hyperplane periods and the elliptic factor of a double octic} (Seven Lines~X),
Hexagon preprint 2612.10036v1, 28 December 2026.
\extlink{https://hexagonmath.org/pdf/2612.10036v1}{hexagonmath.org/pdf/2612.10036v1}.

\bibitem{R7ZK}
Yu.~G.~Zarhin, \emph{The Tate conjecture for powers of ordinary K3
surfaces over finite fields}, J. Algebraic Geom. \textbf{5}
(1996), 151--172.

\bibitem{R7ZC}
Yu.~G.~Zarhin, \emph{The Tate conjecture for powers of ordinary
cubic fourfolds over finite fields}.
\extlink{https://arxiv.org/abs/math/0304014}{arXiv:math/0304014}.

\bibitem{R7Milne}
J.~S.~Milne, \emph{On the Tate and standard conjectures over finite
fields}, \extlink{https://arxiv.org/abs/1907.04143}{arXiv:1907.04143},
\extlink{https://jmilne.org/math/articles/TFF.pdf\#page=14}{author's text}.

\bibitem{R8Ruled}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{A ruled correspondence for reciprocal periods and a reduction by
two dimensions}, Hexagon preprint 2612.10039v1, 28 December 2026.
\extlink{https://hexagonmath.org/pdf/2612.10039v1}{hexagonmath.org/pdf/2612.10039v1}.

\bibitem{Pan}
L.~Pan, \emph{The Fontaine--Mazur conjecture in the residually reducible case}, J. Amer. Math. Soc.
\textbf{35} (2022), 1031--1169. \extlink{https://doi.org/10.1090/jams/991}{doi:10.1090/jams/991};
\extlink{https://arxiv.org/abs/1901.07166}{arXiv:1901.07166}.

\bibitem{Larsen}
M.~Larsen, \emph{Maximality of Galois actions for compatible systems}, Duke Math. J. \textbf{80} (1995),
601--630. \extlink{https://doi.org/10.1215/S0012-7094-95-08021-1}{doi:10.1215/S0012-7094-95-08021-1}.

\bibitem{R8Tate66}
J.~Tate, \emph{Endomorphisms of abelian varieties over finite fields},
Invent. Math. \textbf{2} (1966), 134--144.
\extlink{https://pazuki.perso.math.cnrs.fr/index_fichiers/Tate66.pdf}{Article}.

\bibitem{DeligneWeilII}
P.~Deligne, \emph{La conjecture de Weil.~II}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{52} (1980),
137--252. \extlink{https://doi.org/10.1007/BF02684780}{doi:10.1007/BF02684780}.

\bibitem{KatzMessing}
N.~M.~Katz and W.~Messing, \emph{Some consequences of the Riemann hypothesis for varieties over finite
fields}, Invent. Math. \textbf{23} (1974), 73--77.
\extlink{https://doi.org/10.1007/BF01405203}{doi:10.1007/BF01405203}.

\bibitem{Tsuji}
T.~Tsuji, \emph{$p$-adic \'etale cohomology and crystalline cohomology in the semi-stable reduction case},
Invent. Math. \textbf{137} (1999), 233--411.
\extlink{https://doi.org/10.1007/s002220050330}{doi:10.1007/s002220050330}.

\bibitem{Serre68}
J.-P.~Serre,
\emph{Abelian $\ell$-adic representations and elliptic curves},
W.~A.~Benjamin, New York, 1968; reprinted by A~K~Peters, Wellesley, MA, 1998.
\extlink{https://doi.org/10.1201/9781439863862}{doi:10.1201/9781439863862}.

\bibitem{SerreChebotarev}
J.-P.~Serre, \emph{Quelques applications du th\'eor\`eme de densit\'e de Chebotarev}, Publ. Math. Inst.
Hautes \'Etudes Sci. \textbf{54} (1981), 123--201.
\extlink{https://doi.org/10.1007/BF02698692}{doi:10.1007/BF02698692}.

\bibitem{SerreOpen}
J.-P.~Serre, \emph{Propri\'et\'es galoisiennes des points d'ordre fini des courbes elliptiques}, Invent.
Math. \textbf{15} (1972), 259--331. \extlink{https://doi.org/10.1007/BF01405086}{doi:10.1007/BF01405086}.

\bibitem{Chavdarov}
N.~Chavdarov, \emph{The generic irreducibility of the numerator of the zeta function in a family of curves
with large monodromy}, Duke Math. J. \textbf{87} (1997), 151--180.
\extlink{https://doi.org/10.1215/S0012-7094-97-08707-X}{doi:10.1215/S0012-7094-97-08707-X}.

\bibitem{Ribet}
K.~A.~Ribet, \emph{Galois action on division points of abelian varieties with real multiplications}, Amer.
J. Math. \textbf{98} (1976), 751--804. \extlink{https://doi.org/10.2307/2373815}{doi:10.2307/2373815}.

\bibitem{DPScover}
A.~Dimca, S.~Papadima and A.~I.~Suciu, \emph{Non-finiteness properties of fundamental
groups of smooth projective varieties}, J. reine angew. Math. \textbf{629} (2009), 89--105.
\extlink{https://arxiv.org/abs/math/0609456}{arXiv:math/0609456}.

\bibitem{DipperDotyHu}
R.~Dipper, S.~Doty and J.~Hu,
\emph{Brauer algebras, symplectic Schur algebras and Schur--Weyl duality},
Trans. Amer. Math. Soc. \textbf{360} (2008), no.~1, 189--213.
\extlink{https://doi.org/10.1090/S0002-9947-07-04179-7}{doi:10.1090/S0002-9947-07-04179-7};
\extlink{https://arxiv.org/abs/math/0503545}{arXiv:math/0503545}.

\bibitem{digitHarvey}
D.~Harvey, \emph{Computing zeta functions of arithmetic schemes},
\extlink{https://arxiv.org/abs/1402.3439}{arXiv:1402.3439}.

\bibitem{digitKyng}
M.~Kyng, \emph{Computing zeta functions of algebraic curves using
Harvey's trace formula}, Res. Number Theory \textbf{8} (2022), article 100.
\extlink{https://doi.org/10.1007/s40993-022-00398-7}{doi:10.1007/s40993-022-00398-7}.

\bibitem{R8MilneRational}
J.~S.~Milne, \emph{Rational Tate classes}, Mosc. Math. J.
\textbf{9} (2009), 111--141.
\extlink{https://arxiv.org/abs/0707.3167}{arXiv:0707.3167}.

\bibitem{CodeZenodo}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{Reproducibility supplement to ``Tate classes on all powers of the reductions of a reciprocal threefold''},
software and verification materials, Zenodo, reserved DOI
\href{https://doi.org/10.5281/zenodo.25883853}{10.5281/zenodo.25883853}.
\end{thebibliography}
\end{document}